\documentclass[11pt,letterpaper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[textwidth=6.12in,textheight=9.18in,centering,headsep=16pt]{geometry}
\usepackage{amsmath,amssymb,booktabs}
\usepackage{microtype}
\usepackage[pdfencoding=auto,bookmarksnumbered,hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\numberwithin{equation}{section}
\newcommand{\ArticleTitle}{When Finite Precision Forces Exponentially More Products: Minimax Rigidity and Sign Advantage for Local Filters on the Binary Square}
\makeatletter
\renewcommand{\@settitle}{\begingroup\centering\large\bfseries\@title\par\endgroup}
\makeatother
\title[Finite precision, rigidity, and sign advantage on the binary square]{\ArticleTitle}
\author{Kevin Cui}
\date{December 28, 2026}

\hypersetup{pdftitle={\ArticleTitle},pdfauthor={Kevin Cui},
 pdfsubject={Adversarial table errors and local filters on tensor powers},
 pdfkeywords={Binary symmetric channels, entropy, local filters, tensor powers, worst-case error},
 pdflang={en-US},pdfdisplaydoctitle=true}
\newcommand{\E}{\mathbb E}
\newcommand{\eps}{\varepsilon}

\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\mask}{\mathrm{mask}}
\newcommand{\real}{\mathrm{real}}
\newcommand{\alltab}{\mathrm{all}}
\newcommand{\pos}{\mathrm{pos}}
\allowdisplaybreaks[2]
\begin{document}

\begin{abstract}
How severely do tiny worst-case table errors inflate the number
of local-filter products needed to isolate unchanged label pairs
on the \(n\)-fold weighted binary square? At exchange weight
\(\sqrt{14}\), exact evaluation uses at most
\(3n/4+O_\eps(\sqrt n)\) selector bits, yet under worst-case
root-mean-square table perturbations (including zeros) at critical
precision \(3n/8+C\), even arbitrary complex tables need at least
\(1.244\,n-O_\eps(1)\) bits---and still at least \(n-O_\eps(1)\)
bits after \(n/64\) extra bits of precision. For every exchange
weight \(2\le w<\sqrt{30}\) and all large \(n\), the unconstrained
minimax Frobenius error over arbitrary real tables at critical
precision collapses exactly to a strictly convex
\((n+1)\)-variable program on Hamming distances, attained by
matched single-word indicators with every nonzero optimal real
term forced to be a positive multiple of a matched singleton, and
with a binary hypothesis-testing support transition at
\(w\approx2.55116\). Throughout the critical precision window,
nonnegative tables have optimal selector-bit count pinned down to
a bounded remainder (and exact asymptotic count for
\(\sqrt{14}\le w<\sqrt{30}\)), while signed masks \(\{0,\pm1\}\)
yield an exponential reduction in product count at every fixed or
interior exponentially small margin. Proved via Augustin
information, Walsh dual resampling, coupled
\(\mathbb F_{2^l}\)-affine trees, Sudakov--Fernique comparison,
hybrid squared-channel coupling, and Baker--W\"ustholz bounds,
these theorems give certified length-\(4096\) (\(1\%\) error,
\(w=\sqrt{14}\)) bounds---exact at most \(3200\) bits versus at
least \(5082\) (at least \(4094\) at \(+64\) bits, gap at least
\(894\)), exact nonnegative \(6158\) and \(5387\), and signed
savings at least \(188\) and \(259\) bits---checked by eight
accompanying Python scripts.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:model}
Two labels cross a square, passing unchanged or exchanging at
each site. To recover the unchanged pairs by summing products of
four local tables, how severely do tiny worst-case table errors
inflate the required product count? At exchange weight
\(\sqrt{14}\), exact evaluation uses at most
\(3n/4+O_\eps(\sqrt n)\) selector bits, whereas critical finite
precision forces at least \(1.244\,n-O_\eps(1)\) bits even for
arbitrary complex tables---and at least \(n-O_\eps(1)\) bits
after \(n/64\) extra precision bits. Below weight \(\sqrt{30}\),
the exact minimax real error at critical precision collapses to a
convex program on Hamming distances attained by single-word
indicators, and signs yield an exponential reduction over all
nonnegative tables across the interior precision regime.

\subsection{Model}
Write \(x,y,z,t\in\{0,1\}^n\). For \(w\ge2\) define the
supply and target
\begin{equation}\label{eq:supply}
 W=[x+y=z+t]w^{d_H(x,z)},\qquad X=[x=z][y=t].
\end{equation}
Brackets denote indicators. Addition is over the integers
and \(d_H\) is Hamming distance. Put \(N=2^n,\ L=\sqrt N\).
Use the normalized Frobenius norm
\(\norm P=N^{-1}\norm{P}_{\rm F}\) and inner products linear
in the first argument. Then \(\norm X=1\) and
\(\mu(P)=\langle P,X\rangle=\E_D P\), the uniform
average over diagonal points \((x,y,x,y)\).

A list of \(K\) products returns
\begin{equation}\label{eq:list}
 P=\sum_{i=1}^K P_i,\qquad
 P_i=c_i W f_i(x)g_i(y)h_i(z)\ell_i(t).
\end{equation}
Each table may depend on the whole word. At radius \(u\)
every occurrence of a table \(f\) may change to \(f+\Delta f\)
with
\begin{equation}\label{eq:absolute}
 |\Delta f(v)|\le u L_f,\qquad
             L_f^2=N^{-1}\sum_v |f(v)|^2 .
\end{equation}
This includes zeros. Changes are chosen jointly after the
list is fixed. Each occurrence assigns one perturbed value
per word, independently of constraints on other occurrences.
Scalars and summation are exact.

A list succeeds at a fixed tolerance \(0<\eps<1\) if every
perturbed output \(P'\) satisfies \(\norm{P'-X}\le\eps\).
The precision is \(p=-\log u\), with \(p=\infty\) for exact
evaluation at the same tolerance. Logs have base two unless
written \(\ln\). This differs from a floating-point unit roundoff
\cite[Ch.~2]{Higham}.

For a nominal alphabet \(\mathcal A\), let \(b_n^{\mathcal A}(p)\)
be the least \(\lceil\log K\rceil\) of a successful list,
with value infinity if none succeeds. The alphabets \(\mask,\pos,\pm,\real,\alltab\)
denote \(\{0,1\}\), nonnegative reals, \(\{0,1,-1\}\), reals
and complex numbers. Coefficients and perturbations are
both real or both complex. Claims for real nominal alphabets
cover both conventions unless specified. Complex tables
use complex disks. Only index bits count.
On \(V=\{x,y,z,t\}\) the opposite pairs are \(\{x,z\},\{y,t\}\).
A cross pair uses one terminal from each.

Omit zero products and normalize \(P_i=m_i W\prod_j LQ_{ij}\)
with \(\sum_v |Q_{ij}(v)|^2=1\), absorbing phases.
Then \(m_i=|c_i|L_{f_i}L_{g_i}L_{h_i}L_{\ell_i}\).
This preserves the perturbation sets. Write \(S=\sum_i m_i\).

\subsection{Principal results}
Set
\begin{gather*}
 D_w=1+w^2/2,\qquad G=\log D_w,\\
 T=\norm W=D_w^{n/2},\qquad A=Tu^4,\quad B=Tu^3/L .
\end{gather*}
Each site has four unit weights and two of size \(w\).
Write \(\mathbb P\) for the law \(W^2/(N^2T^2)\) and
\(\mathbb P_*\) for this law conditional on \(x\ne z\).
Both have uniform single-word marginals. The scales \(A,B\)
come from replacing four and three tables, respectively.

\begin{theorem}[Separation at a fixed weight]\label{thm:mainsep}
Let \(w=\sqrt{14}\) and \(0<\eps<1\) be fixed.
Exact evaluation with masks uses at most
\(3n/4+O_\eps(\sqrt n)\) selector bits.
The least feasible integer precision is \(3n/8+O_\eps(1)\).
Even for arbitrary complex tables,
\begin{align}
 b_n^{\alltab}(p)&\ge1.244\,n-O_\eps(1)
             &&(p\le3n/8+C),\label{eq:critsep}\\
 b_n^{\alltab}(p)&\ge n-O_\eps(1)
             &&(p\le25n/64)\label{eq:longsep}
\end{align}
for any fixed \(C\), with the starting length allowed to depend
on \(C\). Both bounds also hold in the all-real model.
\end{theorem}

The proof uses a binary symmetric channel to bound the mass
outside the largest entries of a table. At \(n=4096,\eps=1/100\)
we give finite bounds at precisions \(1538\) and \(1602\)
and exact nonnegative costs (Corollary~\ref{cor:finitesign}).

For the other results first suppose \(G<4\). Define
\begin{align}
  c&=G/2,\quad\beta=(4-G)/8,\quad
          a=(\eps^{-2}-1)^{-1/8},\notag\\
  y_n&=nG/8-\log a,\quad
  d_n=\frac{2^{-\beta n}}{4a\ln2},\quad
  F(z)=\frac{z}{\sqrt{1+z^2}}.\label{eq:parameters}
\end{align}
Thus \(F(A)=\eps\) at \(p=y_n\).

\begin{theorem}[Real feasibility and mask cost]\label{thm:law}
For \(G<4\) and all sufficiently large \(n\), masks and arbitrary
real nominal tables have the same least feasible real precision
\(p_n^\circ\). It satisfies
\begin{equation}\label{eq:width}
                    p_n^\circ=y_n+(4+o(1))d_n.
\end{equation}
At \(p_n^\circ\) every successful real list needs at least
\((1-o(1))4^n\) products. For each fixed \(C>0\) and
\(p_n^\circ\le y_n+g\le y_n+C\),
\begin{equation}\label{eq:law}
     b_n^{\mask}(y_n+g)=cn+4\log(1/g)+O_{\eps,w,C}(1).
\end{equation}
The same cost estimate holds for nonnegative tables with
arbitrary scalar coefficients.
\end{theorem}

The optimum error is given by a convex program in \(n+1\)
variables (Theorem~\ref{thm:projection}). Its support has a
transition governed by binary hypothesis testing.
Two coupled field labels give \eqref{eq:law}. For \(3\le G<4\)
we also give a relative estimate (Theorem~\ref{thm:profile}).

\begin{theorem}[Advantage of signs]\label{thm:advantage}
Let \(G<4\), \(0\le\lambda<\beta\) and
\(0<g_n\le C\) with \(\log(1/g_n)/n\to\lambda\).
Then
\[
 \limsup_n n^{-1} b_n^\pm(y_n+g_n)<c+4\lambda
              =\lim_n n^{-1}b_n^{\pos}(y_n+g_n).
\]
At \(G\ge4\), put \(\tau_c=(G-1)/6\) and
\(u=a_0 2^{-\tau_c n}\) with \(a_0>0\) fixed.
Every successful list requires \(2n-O(1)\) selector bits,
even for arbitrary complex tables. For sufficiently small
\(a_0\) the bound is attained to within a constant by masks.
\end{theorem}

A comparison of random sign matrices controls the worst
correlation on free sites. The converse at high weights uses
modulated Walsh coefficients. At weight two, one extra bit above
minimum integer precision saves \(4\log n+O(1)\) mask selector
bits infinitely often for every tolerance, and linearly many
infinitely often for some fixed tolerances
(Section~\ref{sec:integer}).

\subsection{Related problems and scope}
At weight two \eqref{eq:supply} is the square of arithmetic
tensor geometry \cite{ATG,Eto}. In the notation of
\cite[Remark~7.14]{Eto}, change variables to
\((x,y,z,t)=(a,1-b,1-c,d)\) in the sum
\([a=b][c=d]+[a=d][b=c]\).
The geometric-functional question of
\cite[Problem~7.13]{Eto} concerns a broader class of operations.
We fix the bases and allow only multiplication by local tables.
Modular and blocked tensor comparisons \cite{Gehring} and
the earlier work on output grids, periodic corrections and
mixing restrictions \cite{Cui} have different admissible maps.

With a common mask on each opposite pair, diagonality is
equivalent to injective addition on the two supports, as in
the binary adder channel \cite{MO,Bal}.
Our lists must also control products after deleting individual
tests. We obtain no bounds for arbitrary local linear maps
or general floating-point algorithms.

Dai and Lim \cite{DL} relate numerical stability of bilinear
algorithms to tensor nuclear norm. The sum of products of
norms in \eqref{eq:fourth} plays a related role. Three errors
also probe the mass distribution of a table.
De las Cuevas, Klingler and Netzer \cite{DKN} study positivity
in approximate tensor ranks. Here one decomposition must
work for every perturbation of its factors, with errors
measured after multiplication by \(W\).

\section{A channel converse for arbitrary tables}\label{sec:channel}
Under \(\mathbb P\), \(t\) observes \(x\) through a binary
symmetric channel with crossover \(p_w=1/(2D_w)\).
\subsection{A scalar form of the binary entropy bound}
Let \(K_p\) denote the binary symmetric channel, \(0<p<1/2\).
For \(\alpha>1\) put
\[
 D_\alpha(P\|Q)=\frac1{\alpha-1}\log\sum_y P(y)^\alpha Q(y)^{1-\alpha}.
\]
We use \(D(P\|Q)\) for relative entropy, \(\mathsf{H}\) for
Shannon entropy and \(\mathcal I_\alpha\) for Sibson
information \cite{Sibson,Csiszar}, given by
\[
 \mathcal I_\alpha(\pi,K)
 =\frac{\alpha}{\alpha-1}\log\sum_y
       \left(\sum_x\pi(x)K(y\mid x)^\alpha\right)^{1/\alpha}.
\]
For \(0\le r\le1\), let \(P_a=(1-a,a)\) with
\(h_2(a)=r,\ 0\le a\le1/2\), and define
\begin{equation}\label{eq:aug}
 \mathcal{J}_{\alpha,p}(r)=
    \min_Q\sum_{x=0}^1 P_a(x)D_\alpha(K_p(\cdot\mid x)\|Q).
\end{equation}
This is Augustin information \cite{Augustin} evaluated at a binary input of
given entropy. We abbreviate \(\mathcal{J}_{2,p_w}\) to \(J_w\).

This is a binary case of the entropy concentration problem
in Yu's generalized Mrs.\ Gerber inequality \cite[Th.~5]{YuBL},
following the Shannon case \cite{WZ}. Indeed \(\mathcal I_\alpha\)
for the product channel is the output R\'enyi entropy of order
\(1/\alpha\) at crossover \(p^\alpha/(p^\alpha+(1-p)^\alpha)\)
minus the noise entropy of that order. We derive the scalar
slope needed to discard the largest table entries.

\begin{lemma}\label{lem:aug}
The function \(\mathcal{J}_{\alpha,p}\) is strictly increasing,
strictly convex and \(1\)-Lipschitz on \([0,1]\).
For every distribution \(\pi\) on \(n\)-bit words,
\begin{equation}\label{eq:augblock}
 \mathcal I_\alpha(\pi,K_p^{\otimes n})\ \ge\
       n\mathcal{J}_{\alpha,p}(\mathsf{H}(\pi)/n).
\end{equation}
For the uniform distribution on a Hamming sphere about zero
the gap in \eqref{eq:augblock} is at most \(\log(n+1)\).
\end{lemma}
\begin{proof}
We include the variational step. For a channel \(K\), input
\(P\) and another channel \(V\), write
\(D(V\|K\mid P)=\sum_x P(x)D(V(\cdot\mid x)\|K(\cdot\mid x))\).
By H\"older's inequality \(\mathcal I_\alpha(P,K)\) is
\(\min_Q D_\alpha(PK\|P\times Q)\), with \(PK\) the joint law.
Jensen's inequality inside the logarithm then yields
\begin{align*}
 \mathcal I_\alpha(P,K)
  &\ge\min_Q\sum_x P(x)D_\alpha(K(\cdot\mid x)\|Q)\\
  &\ge I(P,V)-\frac{\alpha}{\alpha-1}D(V\|K\mid P).
\end{align*}
For the second step use the log-sum inequality with weights
\(V(\cdot\mid x)\) and minimize the resulting
\(\sum_x P(x)D(V(\cdot\mid x)\|Q)\).
Equality in this second step is attained for a positive channel
by taking an optimizing \(Q\) and rows
\(V(y\mid x)\) proportional to \(K(y\mid x)^\alpha Q(y)^{1-\alpha}\).
Indeed the minimizer is interior, and differentiation under the
mass constraint gives \(Q(y)=\sum_x P(x)V(y\mid x)\).

For the scalar calculation write \(b=1-2a\),
\(L_p=\operatorname{arctanh}(1-2p)\), \(\delta=\alpha-1\),
and parameterize the output law by
\(Q(0)=(1+\tanh t)/2\). Multiplying the objective by \(\ln2\),
it becomes
\begin{multline*}
   \ln\cosh t-\frac{\alpha}{\delta}\ln\cosh L_p\\
   {}+\frac{1}{\delta}\sum_{j=\pm1}\frac{1+jb}{2}
          \ln\cosh(\alpha L_p-j\delta t).
\end{multline*}
This is strictly convex in \(t\). At \(0<b<1\) the minimizer
lies in \(0<t<L_p\). Put \(z=\tanh(\alpha L_p)\).
Setting the derivative to zero gives
\begin{align*}
 \operatorname{arctanh}b&=U(t)-V(t),\\
 U(t)&=\operatorname{arctanh}\big(\tanh(\alpha t)/z\big),\\
 V(t)&=\operatorname{arctanh}\big(z\tanh(\delta t)\big).
\end{align*}
Indeed the odds \((1+b)/(1-b)\) equal the ratio of
\(\tanh t+\tanh(\alpha L_p+\delta t)\) to
\(\tanh(\alpha L_p-\delta t)-\tanh t\).
Differentiating the optimum with respect to entropy gives
\(\mathcal{J}_{\alpha,p}'(r)=\frac{V(t)}{\delta (U(t)-V(t))}.\)
Now \(U\) is strictly convex and \(V\) strictly concave for
\(t>0\), by differentiating
\(\operatorname{arctanh}(c\tanh t)\). Both vanish at zero
and \(U'(0)>V'(0)>0\). The last ratio is positive and
strictly decreasing in \(t\), which itself decreases as
\(r\) increases. The limiting upper slope at \(r=1\) is
\(z^2/(\alpha-\delta z^2)<1\). This proves the scalar assertions.

For a word \(X\) of law \(\pi\), generate each \(Y_i\)
using an optimizing auxiliary channel for the conditional
law of \(X_i\) given \(X^{i-1}\), independently given \(X\).
Then
\(I(X;Y)\ge\sum_i I(X_i;Y_i\mid X^{i-1})\)
by the chain rule and conditioning. The conditional divergence
cost against \(K_p^{\otimes n}\) is additive. Applying the
variational bound and then convexity to the conditional
entropies proves \eqref{eq:augblock}.
For a uniform sphere of weight \(j\), take the product output
law corresponding to the minimizer in \eqref{eq:aug} for
\(r=h_2(j/n)\), reflecting the law when necessary.
Every input word has the same order-\(\alpha\) divergence to
this product output law, giving an upper bound \(n\mathcal{J}_{\alpha,p}(r)\).
Since \(\log\binom nj\ge nr-\log(n+1)\), the slope bound gives
the last assertion.
\end{proof}

\subsection{From a channel observation to a covering bound}
For a unit vector \(v\) on words let
\[
 S_p(v)=\sum_y\left(\sum_x |v_x|^2 K_p^{\otimes n}(y\mid x)^2
                                           \right)^{1/2}.
\]
Thus \(2\log S_p(v)=\mathcal I_2(|v|^2,K_p^{\otimes n})\).
Let \(t_M(v)\) be its squared mass outside its \(M\) largest
coordinates in absolute value. For \(1\le M\le N\),
\begin{equation}\label{eq:tail}
   t_M(v)\le S_{p_w}(v)\,2^{-n J_w((\log M)/n)/2}.
\end{equation}
Indeed for \(t=t_M(v)>0\) the normalized tail distribution
has maximum point mass at most \(1/(Mt)\). Apply
Lemma~\ref{lem:aug} to this tail, retaining its factor
\(\sqrt t\) in \(S_{p_w}\). Its entropy is at least
\(\max(0,\log M+\log t)\).
Since \(J_w\) is \(1\)-Lipschitz, the resulting lower bound on
\(S_{p_w}(v)\) is at least \(t\,2^{n J_w((\log M)/n)/2}\).

\begin{theorem}[Finite channel converse]\label{thm:entropy}
For every \(w\ge2\) and \(u>0\), any successful real or complex
list has, for each integer \(1\le M\le N\),
\begin{equation}\label{eq:channelbound}
 \frac{4KM^2}{N^2}
   \ge 1-\eps-\frac{2\sqrt2\,\eps}{B}\,2^{-n J_w((\log M)/n)/2}.
\end{equation}
\end{theorem}
\begin{proof}
At \(y,z,t\) perturb by \(u\) times respective unit functions
and multiply each terminal's perturbations by a common independent
sign. The coefficient of the product of the three signs has
norm at most \(\eps\). Project it on \(W r(x)/T\) where
\(r(x)\) are independent fair signs. Take the perturbation
functions at \(y,z\) constant one. At \(t\) choose a phase
separately for each table and word to take the absolute value
of the conditional expectation of \(Q_{ix}(x)r(x)\) given \(t\).
The conditional law of \(x\) given \(t\) is
\(K_{p_w}^{\otimes n}\).
Averaging over \(r\) and using the lower Khintchine inequality
gives
\begin{equation}\label{eq:channeltest}
            \eps\ge (B/\sqrt2)\sum_i m_i S_{p_w}(Q_{ix}).
\end{equation}
The even-function argument in Lemma~\ref{lem:paired} also
holds for complex coefficients inside the modulus.
The same test works at each terminal by symmetry.

For each product cover the diagonal by the rectangle whose
first set is the union of the \(M\) largest-coordinate sets
of \(Q_{ix},Q_{iz}\) and whose second set is the analogous
union for \(Q_{iy},Q_{it}\). Outside its rectangle this term
has diagonal \(L^1\) mass at most
\(\frac12 m_i\sum_j t_M(Q_{ij})\), by
\(2|ab|\le |a|^2+|b|^2\) and Cauchy--Schwarz.
Thus outside all rectangles the nominal mass is bounded by
the last term in \eqref{eq:channelbound}, using
\eqref{eq:tail} and \eqref{eq:channeltest} four times.
The nominal diagonal error has \(L^1\) norm at most \(\eps\)
and the rectangles cover at most \(4KM^2\) pairs. This proves
\eqref{eq:channelbound}.
\end{proof}

The proof works for any supply with unit diagonal whose
squared absolute weights give uniform marginals and, for
each terminal, another terminal observing it through the
same binary symmetric product channel. Use the corresponding
norm and crossover in \eqref{eq:channelbound}.

\subsection{A second converse from two surviving tables}\label{sec:pairenergy}
At small weights we obtain a stronger bound by coupling both
opposite pairs. The entropy argument is related to reverse
small-set expansion for a doubly symmetric binary source
\cite{YuBL,YuDS}.

Put \(q=w^2/2\). For two bit probabilities \(a,b\), let
\(M(a,b)\) be the maximum of
\(\Pr(X\ne Y)\log q-I(X;Y)\)
over couplings of \({\rm Bern}(a),{\rm Bern}(b)\), and put
\(M_w(h_2(a))=M(a,a)\). We claim that \(M_w\) is increasing
and convex and, for independent words of common law \(\pi\),
\begin{equation}\label{eq:pairmoment}
  \log \E_{\pi\times\pi} q^{d_H(X,Y)}
                   \ge n M_w(\mathsf H(\pi)/n).
\end{equation}
For interior marginals the maximizing cell probabilities are
proportional to \(q^{[x\ne y]}e^{s x+t y}\) by differentiation.
The mixed derivative of \((\ln2)M\) is
\({\rm Cov}(X,Y)/\det\Sigma<0\), where \(\Sigma\) is their
covariance matrix. Indeed the value in natural units is the
log normalizer minus \(sa+tb\) and both marginal entropies.
The derivative matrix of \((a,b)\) in the multipliers is
\(\Sigma\), and the cell odds ratio is \(q^{-2}\).
Integrating the mixed derivative over a square gives
\(2M(a,b)\ge M(a,a)+M(b,b)\), including endpoints by continuity.

At \(a=b<1/2\) write \(s=t=-z\), \(z>0\). Then
\begin{align*}
  \psi(z)&=\tfrac12\ln\frac{e^z+q}{e^{-z}+q}
     =\tfrac12\ln\frac{1-a}{a},\\
  M_w'(h_2(a))&=z/\psi(z)-2 .
\end{align*}
Here \(\psi(0)=0\), and \(\psi'\) increases from
\(1/(1+q)\) to \(1/2\) by differentiation.
The asserted monotonicity and convexity follow.
Couple two copies of \(\pi\) successively, using the maximizing
bit coupling given their two pasts with their respective
conditional bit probabilities. Each word retains law \(\pi\).
The relative entropy of this joint law from \(\pi\times\pi\)
is the sum of the expected conditional mutual informations.
The log-sum inequality, the bound on \(2M(a,b)\), convexity
and the entropy chain rule prove \eqref{eq:pairmoment}.

\begin{proposition}\label{prop:pairenergy}
For a successful real or complex list at \(u>0\) set
\(b=\log K,\ L_0=\eps^2/(1-\eps^2)-A^2\).
Then \(L_0>0\) and
\begin{equation}\label{eq:pairconverse}
 b\ge n-4p+1-\log L_0+
 n M_w\left(\left(1-\frac{b-\log(1-\eps^2)}{2n}\right)_+\right).
\end{equation}
\end{proposition}
\begin{proof}
Use the four global signs as in \eqref{eq:fourth}.
Additionally multiply the perturbations at \(x,y\) by
the same independent sign per term. The full replacement is
unchanged. Averaging the two complete-pair coefficients in
squared norm now retains each term separately.

Use normalized tables \(LQ_{ij}\). Split the absolute nominal
diagonal into \(d_i=|P|\cdot |P_i|/\sum_l|P_l|\) on the diagonal
with zero shares at zeros of the denominator.
Write \(b_i=\E_D d_i,\ m=\sum b_i\). Normalize the positive
shares to a joint law on the term index and the two diagonal
words with index probabilities \(\rho_i=b_i/m\) and conditional
marginals \(\pi_i,\pi'_i\) on the two words.
Then \(b_i\pi_i(v)\le m_i|Q_{ix}(v)Q_{iz}(v)|\)
by Cauchy--Schwarz. When \(y,t\) are replaced, the squared
contribution of term \(i\) is
\[
 u^4 N m_i^2\sum_{a,b'} |Q_{ix}(a)Q_{iz}(b')|^2 q^{d_H(a,b')}.
\]
Averaging the summands with interchanged words gives a lower
bound \(u^4 N b_i^2\,2^{n M_w(\mathsf H(\pi_i)/n)}\)
by \eqref{eq:pairmoment}. Use the same argument for the other
pair. The nominal and full terms cost at least
\((1-m)^2+A^2m^2\). The remaining squared budget divided by
\(m^2\) is at most \(L_0\), by maximizing in \(m>0\).
It is strictly positive. Apply the arithmetic-geometric mean
inequality with weights \(\rho_i/2\) on each of the two pairs,
and use \(\mathsf H(\rho)\le b\). This gives
\[
 L_0\ge 2u^4 N\,2^{-b+nM_w(r)},\qquad
 r=\sum_i\rho_i\frac{\mathsf H(\pi_i)+\mathsf H(\pi'_i)}{2n}.
\]
The joint diagonal word law has entropy at least
\(2n+\log(1-\eps^2)\). Indeed
\(\E_D |P|^2\le m^2/(1-\eps^2)\) from the nominal error bound,
and entropy dominates collision entropy.
The entropy chain rule gives
\(2nr+b\ge2n+\log(1-\eps^2)\), proving \eqref{eq:pairconverse}.
\end{proof}

At a fixed positive margin and \(G<4\), the two converses give
the curve in Fig.~\ref{fig:rates}. Let \(r_w\in(0,2)\)
solve \(r_w=1-c+M_w(1-r_w/2)\). The right side is
decreasing from \(c\) to \(1-c\). We have
\begin{equation}\label{eq:ratecurve}
 \liminf_n\frac{b_n^{\alltab}(y_n+g)}n\ge
 \max\left\{r_w,\ \sup_{J_w(r)>2\beta}(2-2r)\right\}.
\end{equation}
The supremum over \(0\le r\le1\), ignored if empty, follows
from \eqref{eq:channelbound} with \(M=\lceil2^{rn}\rceil\).
The other term follows from \eqref{eq:pairconverse}.
At weight two, \(r_w>0.5565\), as seen by taking
\(a=b=0.1999\) and both off-diagonal cells \(0.18584\) in
the definition of \(M\). Indeed \(h_2(a)<1-0.5565/2\)
and the resulting objective exceeds \(0.5565-1+c\).

\begin{figure}[tb]
\centering
\begingroup
\setlength{\unitlength}{1pt}
\footnotesize
\begin{picture}(246,164)
 \put(23,158){\makebox(0,0)[l]{Selector bits per site}}
 \linethickness{0.3pt}
 \put(23,24){\line(1,0){213}}
 \put(23,24){\line(0,1){123}}
 \put(18,24){\makebox(0,0)[r]{0}}
 \put(18,54){\makebox(0,0)[r]{0.5}}
 \put(18,84){\makebox(0,0)[r]{1}}
 \put(18,114){\makebox(0,0)[r]{1.5}}
 \put(18,144){\makebox(0,0)[r]{2}}
 \multiput(20,54)(0,30){4}{\line(1,0){3}}
 \multiput(61.7,21)(86,0){3}{\line(0,1){3}}
 \put(61.7,14){\makebox(0,0){2}}
 \put(147.7,14){\makebox(0,0){3}}
 \put(233.7,14){\makebox(0,0){4}}
 \put(128,3){\makebox(0,0){$G=\log_2(1+w^2/2)$}}
 \linethickness{0.55pt}
 \multiput(26,69)(6,0){35}{\line(1,0){3.8}}
 \put(230,62){\makebox(0,0)[r]{Exact upper bound}}
 \linethickness{0.7pt}
 \qbezier(26.007,71.549)(129.8535,107.7745)(233.7,144)
 \put(115,118){\makebox(0,0)[r]{Nonnegative tables}}
 \put(103,111){\line(0,-1){11}}
 \linethickness{1.05pt}
\qbezier(26.007,57.391)(26.653,57.410)(27.300,57.428)
\qbezier(27.300,57.428)(28.160,57.452)(29.020,57.475)
\qbezier(29.020,57.475)(29.880,57.497)(30.740,57.519)
\qbezier(30.740,57.519)(31.600,57.540)(32.460,57.561)
\qbezier(32.460,57.561)(33.320,57.580)(34.180,57.600)
\qbezier(34.180,57.600)(35.040,57.618)(35.900,57.636)
\qbezier(35.900,57.636)(36.760,57.653)(37.620,57.670)
\qbezier(37.620,57.670)(38.480,57.686)(39.340,57.702)
\qbezier(39.340,57.702)(40.200,57.716)(41.060,57.731)
\qbezier(41.060,57.731)(41.920,57.744)(42.780,57.758)
\qbezier(42.780,57.758)(43.640,57.770)(44.500,57.783)
\qbezier(44.500,57.783)(45.360,57.794)(46.220,57.806)
\qbezier(46.220,57.806)(47.080,57.816)(47.940,57.827)
\qbezier(47.940,57.827)(48.800,57.837)(49.660,57.846)
\qbezier(49.660,57.846)(50.520,57.855)(51.380,57.863)
\qbezier(51.380,57.863)(52.240,57.871)(53.100,57.879)
\qbezier(53.100,57.879)(53.960,57.886)(54.820,57.893)
\qbezier(54.820,57.893)(55.680,57.899)(56.540,57.905)
\qbezier(56.540,57.905)(57.400,57.910)(58.260,57.916)
\qbezier(58.260,57.916)(59.120,57.920)(59.980,57.925)
\qbezier(59.980,57.925)(60.840,57.929)(61.700,57.933)
\qbezier(61.700,57.933)(62.560,57.936)(63.420,57.939)
\qbezier(63.420,57.939)(64.280,57.941)(65.140,57.944)
\qbezier(65.140,57.944)(66.000,57.946)(66.860,57.947)
\qbezier(66.860,57.947)(67.720,57.949)(68.580,57.950)
\qbezier(68.580,57.950)(69.440,57.950)(70.300,57.951)
\qbezier(70.300,57.951)(71.160,57.951)(72.020,57.951)
\qbezier(72.020,57.951)(72.880,57.951)(73.740,57.950)
\qbezier(73.740,57.950)(74.600,57.949)(75.460,57.948)
\qbezier(75.460,57.948)(76.320,57.946)(77.180,57.944)
\qbezier(77.180,57.944)(78.040,57.942)(78.900,57.940)
\qbezier(78.900,57.940)(79.760,58.299)(80.620,58.657)
\qbezier(80.620,58.657)(81.480,59.250)(82.340,59.842)
\qbezier(82.340,59.842)(83.200,60.429)(84.060,61.016)
\qbezier(84.060,61.016)(84.920,61.597)(85.780,62.178)
\qbezier(85.780,62.178)(86.640,62.754)(87.500,63.330)
\qbezier(87.500,63.330)(88.360,63.900)(89.220,64.471)
\qbezier(89.220,64.471)(90.080,65.036)(90.940,65.602)
\qbezier(90.940,65.602)(91.800,66.162)(92.660,66.723)
\qbezier(92.660,66.723)(93.520,67.278)(94.380,67.834)
\qbezier(94.380,67.834)(95.240,68.385)(96.100,68.936)
\qbezier(96.100,68.936)(96.960,69.482)(97.820,70.028)
\qbezier(97.820,70.028)(98.680,70.570)(99.540,71.112)
\qbezier(99.540,71.112)(100.400,71.650)(101.260,72.187)
\qbezier(101.260,72.187)(102.120,72.721)(102.980,73.254)
\qbezier(102.980,73.254)(103.840,73.783)(104.700,74.312)
\qbezier(104.700,74.312)(105.560,74.837)(106.420,75.363)
\qbezier(106.420,75.363)(107.280,75.884)(108.140,76.405)
\qbezier(108.140,76.405)(109.000,76.923)(109.860,77.440)
\qbezier(109.860,77.440)(110.720,77.954)(111.580,78.468)
\qbezier(111.580,78.468)(112.440,78.978)(113.300,79.488)
\qbezier(113.300,79.488)(114.160,79.995)(115.020,80.502)
\qbezier(115.020,80.502)(115.880,81.005)(116.740,81.508)
\qbezier(116.740,81.508)(117.600,82.008)(118.460,82.508)
\qbezier(118.460,82.508)(119.320,83.005)(120.180,83.502)
\qbezier(120.180,83.502)(121.040,83.996)(121.900,84.489)
\qbezier(121.900,84.489)(122.760,84.980)(123.620,85.470)
\qbezier(123.620,85.470)(124.480,85.958)(125.340,86.445)
\qbezier(125.340,86.445)(126.200,86.930)(127.060,87.415)
\qbezier(127.060,87.415)(127.920,87.897)(128.780,88.379)
\qbezier(128.780,88.379)(129.640,88.858)(130.500,89.337)
\qbezier(130.500,89.337)(131.360,89.813)(132.220,90.290)
\qbezier(132.220,90.290)(133.080,90.764)(133.940,91.238)
\qbezier(133.940,91.238)(134.800,91.709)(135.660,92.180)
\qbezier(135.660,92.180)(136.520,92.649)(137.380,93.118)
\qbezier(137.380,93.118)(138.240,93.585)(139.100,94.051)
\qbezier(139.100,94.051)(139.960,94.516)(140.820,94.980)
\qbezier(140.820,94.980)(141.680,95.442)(142.540,95.904)
\qbezier(142.540,95.904)(143.400,96.364)(144.260,96.824)
\qbezier(144.260,96.824)(145.120,97.281)(145.980,97.739)
\qbezier(145.980,97.739)(146.840,98.195)(147.700,98.651)
\qbezier(147.700,98.651)(148.560,99.104)(149.420,99.558)
\qbezier(149.420,99.558)(150.280,100.010)(151.140,100.462)
\qbezier(151.140,100.462)(152.000,100.912)(152.860,101.362)
\qbezier(152.860,101.362)(153.720,101.810)(154.580,102.259)
\qbezier(154.580,102.259)(155.440,102.705)(156.300,103.152)
\qbezier(156.300,103.152)(157.160,103.597)(158.020,104.042)
\qbezier(158.020,104.042)(158.880,104.485)(159.740,104.929)
\qbezier(159.740,104.929)(160.600,105.370)(161.460,105.812)
\qbezier(161.460,105.812)(162.320,106.253)(163.180,106.693)
\qbezier(163.180,106.693)(164.040,107.132)(164.900,107.572)
\qbezier(164.900,107.572)(165.760,108.009)(166.620,108.447)
\qbezier(166.620,108.447)(167.480,108.884)(168.340,109.321)
\qbezier(168.340,109.321)(169.200,109.756)(170.060,110.191)
\qbezier(170.060,110.191)(170.920,110.626)(171.780,111.060)
\qbezier(171.780,111.060)(172.640,111.494)(173.500,111.927)
\qbezier(173.500,111.927)(174.360,112.360)(175.220,112.792)
\qbezier(175.220,112.792)(176.080,113.224)(176.940,113.655)
\qbezier(176.940,113.655)(177.800,114.086)(178.660,114.517)
\qbezier(178.660,114.517)(179.520,114.947)(180.380,115.378)
\qbezier(180.380,115.378)(181.240,115.807)(182.100,116.237)
\qbezier(182.100,116.237)(182.960,116.666)(183.820,117.095)
\qbezier(183.820,117.095)(184.680,117.524)(185.540,117.953)
\qbezier(185.540,117.953)(186.400,118.381)(187.260,118.810)
\qbezier(187.260,118.810)(188.120,119.238)(188.980,119.667)
\qbezier(188.980,119.667)(189.840,120.095)(190.700,120.523)
\qbezier(190.700,120.523)(191.560,120.951)(192.420,121.380)
\qbezier(192.420,121.380)(193.280,121.808)(194.140,122.237)
\qbezier(194.140,122.237)(195.000,122.666)(195.860,123.095)
\qbezier(195.860,123.095)(196.720,123.524)(197.580,123.954)
\qbezier(197.580,123.954)(198.440,124.384)(199.300,124.814)
\qbezier(199.300,124.814)(200.160,125.245)(201.020,125.676)
\qbezier(201.020,125.676)(201.880,126.108)(202.740,126.540)
\qbezier(202.740,126.540)(203.600,126.973)(204.460,127.406)
\qbezier(204.460,127.406)(205.320,127.841)(206.180,128.276)
\qbezier(206.180,128.276)(207.040,128.713)(207.900,129.149)
\qbezier(207.900,129.149)(208.760,129.588)(209.620,130.027)
\qbezier(209.620,130.027)(210.480,130.469)(211.340,130.910)
\qbezier(211.340,130.910)(212.200,131.354)(213.060,131.799)
\qbezier(213.060,131.799)(213.920,132.247)(214.780,132.695)
\qbezier(214.780,132.695)(215.640,133.147)(216.500,133.599)
\qbezier(216.500,133.599)(217.360,134.055)(218.220,134.512)
\qbezier(218.220,134.512)(219.080,134.975)(219.940,135.437)
\qbezier(219.940,135.437)(220.800,135.906)(221.660,136.376)
\qbezier(221.660,136.376)(222.520,136.853)(223.380,137.331)
\qbezier(223.380,137.331)(224.240,137.819)(225.100,138.307)
\qbezier(225.100,138.307)(225.960,138.808)(226.820,139.309)
\qbezier(226.820,139.309)(227.680,139.828)(228.540,140.346)
\qbezier(228.540,140.346)(229.400,140.890)(230.260,141.433)
\qbezier(230.260,141.433)(231.120,142.017)(231.980,142.601)
\qbezier(231.980,142.601)(232.840,143.300)(233.700,144.000)
 \put(147.7,114){\circle*{3}}
 \put(147.7,98.651){\circle*{3}}
 \put(91,39){\makebox(0,0){General lower bound}}
 \linethickness{0.5pt}
 \put(91,46){\line(0,1){15}}
\end{picture}
\endgroup
\caption{Rates at a fixed positive precision margin for \(G<4\).
The straight line is the optimal rate for nonnegative tables.
The curved lower bound \eqref{eq:ratecurve} applies even to complex
tables. The dashed line is the exact-evaluation construction
of \eqref{eq:exactcos}. The two dots mark \(G=3\).
The graph interpolates numerical evaluations of the formulas.
The finite comparisons below use rational bounds.}
\label{fig:rates}
\end{figure}

\subsection{Separation from exact evaluation}
For exact evaluation take \(n=4m\). On each half \(I,J\)
pair the sites and independently choose a uniform \(r\)-dimensional
subspace \(C\) of \(\mathbb F_2^m\). Repeat each code bit twice.
On \(I\) require \(x,z\) to belong to a coset \(A\) of the
repeated code. On each of \(y,t\), subtract a representative
of \(A\) modulo two. Require that \(C\) contain no nonzero
word supported on the set of pairs with equal residual bits.
This set is independent of the representative. Reverse the roles on \(J\).
Use all coset pairs with coefficient one.

If \(x_I,z_I\) differ, they differ on the repetition of a
nonzero codeword. Throughout its support the supply forces
\(y_I\) to agree with \(z_I\) and \(t_I\) with \(x_I\).
Either additional test fails. The same holds on \(J\),
so the list produces only zeros and ones on the diagonal
and vanishes elsewhere. A uniform diagonal point determines
the two cosets. If \(j\) pairs have unequal residual bits,
the expected number of forbidden nonzero words is at most
\(2^{r-j}\) by the subspace membership probability
\((2^r-1)/(2^m-1)\). Conditional on the constrained word,
the opposite word is uniform, hence \(j\) is binomial.
Some choice has squared loss at most
\begin{equation}\label{eq:exactcos}
    2^{1-m}\sum_{j=0}^m\binom mj\min(1,2^{r-j}).
\end{equation}
Taking \(r=\lfloor m/2-C_\eps\sqrt m\rfloor\) and splitting
the sum halfway between \(r\) and \(m/2\), Chebyshev's
inequality gives the desired error for large fixed \(C_\eps\).
The cost is \(n-2r=3n/4+O_\eps(\sqrt n)\). Fewer than four
remaining sites use one bit each via the two products
\(W_{\rm site}[x=j][z=j]\), \(j=0,1\).
This construction works for every \(w\) and requires a positive
target tolerance. At zero tolerance the fiber \(x+y=\mathbf 1\)
requires at least \(N\) products even with exact complex tables.
Dividing out the nonvanishing supply on that fiber leaves an
identity matrix expressed as a sum of rank-one matrices.
The one-bit construction at each site attains this count.

\begin{proof}[Proof of Theorem~\ref{thm:mainsep}]
At \(G=3\), one has \(p_w=1/16\) and \(B=2^{n-3p}\).
For a binary input with probability \(a\) of a one and auxiliary
conditional flip probabilities \(v_0,v_1\), put
\begin{align}
 J(a,v_0,v_1)
 &=h_2((1-a)v_0+a(1-v_1))\notag\\
 &\quad-\sum_{j=0}^1 P_a(j)\big(h_2(v_j)+2D(v_j\|1/16)\big),
 \label{eq:witness}
\end{align}
where \(D\) here denotes binary relative entropy.
The variational step of Lemma~\ref{lem:aug} gives
\(J_w(h_2(a))\ge J(a,v_0,v_1)\).
For the two choices
\[
\begin{array}{@{}ccccc@{}}
 \toprule
 a&v_0&v_1& h_2(a)<&J(a,v_0,v_1)>\\
 \midrule
 .07325&.036&.0005&.378&1/4\\
 .109&.028&.0007&.5&11/32\\
 \bottomrule
\end{array}
\]
take \(M=\lceil 2^{.378 n}\rceil\) and \(\lceil2^{n/2}\rceil\),
respectively. The subtracted term involving \(B\) in
\eqref{eq:channelbound} tends to zero for the respective
precision ranges of the theorem. This proves both lower bounds.

For any \(w\), Cauchy--Schwarz gives \(|\mu(P)|\le S\).
Perturb each normalized table by a
constant of modulus \(u\), arranging the product of the phases
to cancel the coefficient phase. Multiply the perturbations at
each terminal by a common independent sign. Averaging the
squared error over the signs and retaining the constant and
fourth-order terms gives
\begin{equation}\label{eq:fourth}
       \eps^2\ge |1-\mu(P)|^2+A^2 S^2\ge F(A)^2 .
\end{equation}
This requires \(p\ge 3n/8-O_\eps(1)\) at \(G=3\).
Conversely, for all \(N^2\) matched singleton masks with
unit coefficients, the norm of the perturbation is at most
\begin{equation}\label{eq:singletons}
   4u/L+2u^2+4u^2 T/L^2+4B+A .
\end{equation}
A single error or a complete-pair error leaves only the
diagonal, with respectively one or at most \(N\) possible
indices. For cross, triple and full replacements at most
\(1,N,N^2\) terms contribute at any point.
Substitute \(p=3n/8+C\) with \(C\) large enough to obtain
the precision assertion.
\end{proof}

\begin{example}[An unrestricted finite gap]\label{ex:main}
Set \(w=\sqrt{14}, n=4096,\eps=1/100\).
At \(p=1537\) we have \(A=1/16\) and \eqref{eq:fourth}
excludes success. At \(p=1538\) the right side of
\eqref{eq:singletons} is below \(1/100\).
For the selector converse take \(M=2^m\) in
\eqref{eq:channelbound}. The rows below give witnesses in
\eqref{eq:witness} with \(4096h_2(a)<m\) and
\(2048J(a,v_0,v_1)>j\).
\[
\begin{array}{@{}rcccrrr@{}}
 \toprule
 p&a&v_0&v_1&m&j&-\log B\\
 \midrule
 1538&.0736&.0358&.0005&1554&514&518\\
 1602&.109&.028&.0007&2048&719&710\\
 \bottomrule
\end{array}
\]
In both rows \(1-\eps-3\eps\,2^{-j}/B>1/2\).
The count in bits is at least \(2n-2m-2\), giving \(5082\)
and \(4094\), respectively.
At exact evaluation \eqref{eq:exactcos} for \(m=1024,r=448\)
is below \(10^{-4}\), with mask cost \(3200\).
The two differences are at least \(1882\) and \(894\) bits.
These compare the same target and tolerance, with an exact
upper bound using only masks.
\end{example}

For rational entropy bounds reduce logarithm arguments by
powers of two to \(x\in[1,2]\). With \(z=(x-1)/(x+1)\), the
first fifteen terms \(2\sum_{i=0}^{14}z^{2i+1}/(2i+1)\)
underestimate \(\ln x\) by at most \(2z^{31}/(31(1-z^2))\).

\section{An exact finite optimization for real tables}\label{sec:projection}

Take \(G<4\) and \(u=aD_w^{-n/8}\) with all estimates
uniform for \(a\) in compact subintervals of \((0,\infty)\).
Write \(\E_*\) for expectation under \(\mathbb P_*\).

For \(i=(a_1,a_2)\) put \(i_x=i_z=a_1,\ i_y=i_t=a_2\).
Set \(s=u/L,\ \gamma=1-2s,\ d=\gamma+u^2\). Define
\begin{equation}\label{eq:kernel}
 C_i(v)=\prod_{j\in V}\big(u+L\gamma[v_j=i_j]\big),\qquad
 \mathcal{C} b=N^{-2}W\sum_i b_i C_i,
\end{equation}
where \(v=(x,y,z,t)\), \(V=\{x,y,z,t\}\) and
\(v_j\) is the word at terminal \(j\).
For a singleton table \(L[v_j=i_j]\) of unit root mean square,
the factor in \eqref{eq:kernel} comes from adding \(-u\) at the
anchor and \(+u\) elsewhere. The unnormalized singleton product
has coefficient \(b_i\).

\begin{theorem}[Projection formula]\label{thm:projection}
For all sufficiently large \(n\), the best worst-case error for
arbitrary real nominal tables, even allowing complex coefficients
and perturbations, equals
\begin{equation}\label{eq:qp}
          E_{\rm bin}=\min_{b_i\ge0}\norm{\mathcal{C}b-X}.
\end{equation}
The minimum is attained as a worst-case error by the singleton
list with the minimizing coefficients. These coefficients depend
only on \(d_H(a_1,a_2)\). Thus the optimization has \(n+1\)
unknowns. At the optimum every nonzero product of a list over
the reals must be a positive multiple of a matched singleton product.
\end{theorem}

To evaluate the objective, put \(\pi_j=2^{-n}\binom nj\),
write \(b_j\) for the common coefficient at distance \(j\),
and put \(\bar b=\sum_j\pi_j b_j\),
\(c_4=u^4+4\gamma u^3/L\) and \(c_2=u^2\gamma^2/N\).
Then its square is
\begin{align}
 &\sum_{j=0}^n\pi_j\left(1-\gamma^2 b_j-(d^2-\gamma^2)\bar b\right)^2
       \notag\\
 &\quad+\sum_{j=1}^n\pi_j\sum_{m=1}^j\binom jm w^{2m}
       \left(c_4\bar b+2c_2(b_j+b_{j-m})\right)^2 .
       \label{eq:layers}
\end{align}
Indeed, of the \(j\) differing sites exactly \(m\) exchange.
The four cross distances are \(j,j,j-m,j-m\).
For a short check take \(n=2,w=2,u=1/4\).
Direct minimization of \eqref{eq:layers} gives
\((24617216,26001664,24617216)/17897049\) with squared loss
\(132096/1988561\), strictly less than the best constant loss
\(2048/30609\). Yet with \(+u\)
even at anchors the squared error exceeds \(2\), precluding
this optimizer at short lengths.

\subsection{Normal equations}\label{sec:kkt}
The diagonal of \(\mathcal{C}\) as a map from coefficients to
diagonal entries is the tensor square of
\(\gamma I+u^2{\bf J}\), where \({\bf J}\) replaces a vector by
its mean. This map is invertible for large \(n\). The objective
squared is strictly convex and coercive. By uniqueness, the
minimizer \(b\) is invariant under common bit flips and permutations
of the coordinates. In particular every row and column has the
same average \(\bar b\). Write
\((\mathcal{C}b-X)_{\rm diag}=-D,\ (\mathcal{C}b-X)_{\rm off}=W R.\)
Put \(\bar D=\E_D D\) and \(\bar R=\E_* R\).
Direct expansion gives
\begin{align}
 D_i&=1-\gamma^2 b_i-(d^2-\gamma^2)\bar b,\label{eq:diagkkt}\\
 R(v)&=c_4\bar b+\frac{u^2\gamma^2}{N}
        \sum_{j\in\{x,z\},\,k\in\{y,t\}} b_{v_j,v_k}.
        \label{eq:offkkt}
\end{align}
By symmetry, \(R\,d\mathbb P_*\) has uniform marginals
after normalization. Put \(H_0=(T^2-1)c_4\bar R\) and
\[
 H_i=(T^2-1)u^2 N\gamma^2
    \E_* R\!\!\sum_{j\in\{x,z\},\,k\in\{y,t\}}
                  [v_j=a_1][v_k=a_2].
\]
Thus \(H_0+H_i=(T^2-1)\E_* RC_i\).
The normal equations for \eqref{eq:qp} are
\begin{equation}\label{eq:kkt}
 \gamma^2D_i+(d^2-\gamma^2)\bar D\le H_0+H_i,
       \qquad\text{with equality if } b_i>0 .
\end{equation}

We collect uniform estimates, writing \(f\asymp g\) for two-sided
bounds by positive constant multiples. The constant trial vector
\(b_i=(1+A^2)^{-1}\) gives error \(F(A)+o(1)\) by
\eqref{eq:diagkkt}--\eqref{eq:offkkt}. Hence
\(|1-d^2\bar b|=|\bar D|\le 1-\delta\) for some \(\delta>0\),
so \(\bar b\asymp1\). Now \(R\ge c_4\bar b\), whence \(H_0\)
is bounded below by a positive constant. Equations
\eqref{eq:diagkkt} and \eqref{eq:kkt} on the positive support,
and \eqref{eq:diagkkt} alone elsewhere, give
\begin{equation}\label{eq:bounded}
 \begin{gathered}
 D_i\asymp1,\qquad 0\le b_i\le2,\qquad R(v)\asymp 1/T,\\
 H_0\asymp1,\qquad N^{-2}\sum_i H_i=O(B^2).
 \end{gathered}
\end{equation}
The last two estimates follow by substitution. In particular
\(H_i=O(1)\) on the positive support. Eliminating \(D_i\) shows
\(b_i=(b_*-H_i/\gamma^4)_+\) for a constant \(b_*>0\).
Consequently
\begin{equation}\label{eq:rows}
      N^{-2}\sum_i |b_i-\bar b|\le 2 N^{-2}\sum_i H_i/\gamma^4=o(1).
\end{equation}
By invariance the same bound holds for the mean deviation in
\emph{every} row and every column.

\subsection{A paired choice of signs}\label{sec:means}
We will pair two distributions on signs to control the means
at individual words and the products of signs at distinct words.

Let \(\xi\) be a vector of independent fair signs on a finite set.
Call a law \emph{ordinary} if it is the product law, and
\emph{weighted} if it is a mixture of laws with density
\((w\cdot\xi)^2\) for \(w\ge0,\ \|w\|_2=1\).
In either law we can multiply the whole vector by a single
random sign \(\lambda\) depending on \(\xi\) and the mixture
component. Write \(k\) and \(l\) for the respective possible
mean vectors \(\E\lambda\xi\). Under the ordinary law, distinct
coordinates of \(\lambda\xi\) have zero product mean. Under one
weighted component this mean is \(2w_jw_k\) at \(j\ne k\).
The Euclidean norms of the mean vectors are bounded by
\(1,\sqrt3\), respectively, by Bessel's inequality under the
product law and \(\E(w\cdot\xi)^4\le3\).

\begin{lemma}\label{lem:paired}
For every nonnegative unit vector \(v\) there are nonnegative
ordinary and weighted means \(k,l\), respectively, such that
\begin{equation}\label{eq:paired}
 k_j l_j\ge v_j^2,\qquad
 \tfrac12 v\cdot(k+l)\ge 1+\tfrac1{32}\sqrt{1-\|v\|_\infty^2}.
\end{equation}
All choices, including \(w\), can be confined to the support of \(v\).
\end{lemma}
\begin{proof}
Work on the support of \(v\). Since the sample space is
finite and the allowable weights form a compact set, the
attainable means in each case
form a compact convex set. The ordinary means contain the
Euclidean ball of radius \(1/\sqrt2\), by the sharp lower
Khintchine inequality \cite{Szarek}. Indeed their support
function at \(a\) is \(\E|a\cdot\xi|\). For a direct proof,
the even function \(|a\cdot\xi|\) has no degree-one Walsh
coefficients. Its variance is at most half its sum of squared
coordinate differences divided by four, by the Walsh expansion \cite{OD}.
Taking absolute values cannot increase any difference, so
\(\Var |a\cdot\xi|\le\|a\|_2^2/2\).

Suppose first that \(\|v\|_\infty\le 1/\sqrt2\).
Take \(k=v/\sqrt2\). We claim there is a weighted mean
\(l\ge\sqrt2 v\) coordinatewise. Otherwise separation from
\(\sqrt2 v+\mathbb R_+^m\), in dimension \(m\), gives a
nonnegative unit vector \(a\) at which the support function
of the weighted means is less than \(\sqrt2\,a\cdot v\).
If \(\max a_j\le 1/\sqrt2\), take \(w=a\) and
\(\lambda=\operatorname{sign}(a\cdot\xi)\), using a fair sign
at a zero. The support function is at least
\(\E|a\cdot\xi|^3\ge\sqrt2\).
To see the last inequality, hold the sum of squares of two
coefficients fixed. Conditional on the rest of the sum \(b\),
their average contributes
\(\frac12(\phi((a_i+a_j)^2)+\phi((a_i-a_j)^2))\), where
\[
  \phi(t)=\tfrac12(|b+\sqrt t|^3+|b-\sqrt t|^3)
   =\begin{cases}
    |b|^3+3|b|t,&t\le b^2,\\
    t^{3/2}+3b^2\sqrt t,&t\ge b^2 .
   \end{cases}
\]
This function is convex. Moving the two squared coefficients
farther apart decreases the displayed average. Repeating until
two squares equal \(1/2\) and all others vanish proves the bound.

If instead \(a_1>1/\sqrt2\) after relabeling, write
\(a=a_1 e_1+r z\), where \(z\perp e_1\) is a nonnegative unit
vector. Take \(w=(e_1+z)/\sqrt2,\ \lambda=\xi_1\).
The weighted mean is \(e_1+z\), and its inner product with
\(a\) is \(a_1+r\ge\sqrt2\,a\cdot v\), by \(v_1\le1/\sqrt2\).
When \(r=0\) the mean \(e_1\) suffices. This contradiction
proves the claim. The second inequality in \eqref{eq:paired}
follows from \(3/(2\sqrt2)>1+1/32\).

Finally let \(v=a e_1+r z\) with \(a>1/\sqrt2\).
For \(r=0\) take \(k=l=e_1\).
Otherwise use \(l=e_1+z\) as above and
\(k=a^2 e_1+r^2 z=(a^2-r^2)e_1+2r^2(e_1+z)/2.\)
This is an ordinary mean by the ball inclusion.
The first inequality is equality. The other left side equals
\((a+r)(1-ar/2)\), whose square exceeds one by
\(ar(1-7ar/4+(ar)^2/2)\ge ar/4\).
This gives the stated constant.
\end{proof}

\subsection{A common test for arbitrary real tables}\label{sec:dualmask}
Let \(r,s'\) be independent fields of independent fair signs on
the words. Put
\(\omega(v)=r(x)r(z)s'(y)s'(t),\ Z=\omega(\mathcal{C}b-X).\)
Since \(\omega=1\) on the diagonal, \eqref{eq:kkt} gives
\(\langle-X,Z\rangle=\norm Z^2=E_{\rm bin}^2\).
For each product \(P_i\) we will choose admissible perturbations,
depending on these two fields, for which
\begin{equation}\label{eq:dual}
                   \E\langle P_i',Z\rangle\ge0 .
\end{equation}
The same two fields define \(Z\) for all products.
The choices for different products can be made separately given
the fields. Summing and applying Cauchy--Schwarz proves the
lower bound. Real nominal tables with complex coefficients are
covered by taking real parts with real perturbations.

Normalize all four tables to root mean square one, absorb the
coefficient sign, and suppress its positive magnitude. Write
the normalized tables as \(LQ_j\) with \(\sum_w Q_j(w)^2=1\).
For \(\sigma=\pm1\) define
\begin{align*}
 p^\sigma(a)&=(\sigma Q_x(a)Q_z(a))_+,&
 r^\sigma(b')&=(\sigma Q_y(b')Q_t(b'))_+,\\
 P_\sigma&=\sum_a p^\sigma(a),&
 R_\sigma&=\sum_{b'} r^\sigma(b').
\end{align*}
Put \(m=\sum_\sigma P_\sigma R_\sigma\).
Both sums \(\sum_\sigma P_\sigma,\sum_\sigma R_\sigma\)
are at most one. The positive part of the nominal diagonal
has mass \(m\). Use sector \(\sigma\) with probability
\(\sqrt{P_\sigma R_\sigma}\), valid by Cauchy--Schwarz.
Within this sector multiply \(Q_x,Q_y\) by \(\sigma\).
This preserves the product and its allowed perturbations and
makes both chosen pair products positive on their supports.
Use Lemma~\ref{lem:paired} for the profiles
\[
 v_1(a)=\sqrt{p^\sigma(a)/P_\sigma},\qquad
 v_2(b')=\sqrt{r^\sigma(b')/R_\sigma}.
\]
Only sectors of positive probability are used.

\emph{Realizing the two laws.}
Choose one opposite pair by a fair coin for the weighted law.
Suppose it is the first. Fix the desired mixture component
\(w\). Write \(\theta(a)\) for the common sign of \(Q_x,Q_z\)
on the chosen support and set it to one outside. Sample a
Walsh character \(\chi\) with conditional probabilities
\(N^{-1}\left|\sum_a w_a r(a)\theta(a)\chi(a)\right|^2.\)
These sum to one by Parseval. Conditional on \(\chi\), the field
\(\xi(a)=r(a)\theta(a)\chi(a)\) has density
\((w\cdot\xi)^2\) relative to independent signs. The other
transformed field, formed using \(s'\), its own signs and
the same \(\chi\), is independent with the ordinary law.
This follows by multiplying the original fields by the fixed
signs in the probability formula. Choose \(\lambda\) as in
the lemma and add \(u e\) with \(e=\lambda r\chi\) to both
tables in the first pair. Do the same for the second pair
with its own orientation sign. Interchange the rules when
the second pair is chosen. In the unused probability use
the trivial character and independent fair orientation signs
on the two pairs.

\emph{Off-diagonal gain.}
On the supply \(\prod_j e_j(v_j)=\omega(v)\), since the
four words have zero bitwise sum modulo two.
After multiplication by \(\omega\) the perturbed product with
\(W\) removed is \(\prod_j (u+LQ_j e_j)\).
Off the diagonal each opposite pair occupies distinct words.
Hence every monomial has nonnegative expectation by the first
and second moments, including outside the chosen supports
where the unused signs have zero mean. Write
\(Q=(T^2-1)\bar R,\ f(v)=v\cdot(k+l)/2.\)
By the uniform marginals of \(R\,d\mathbb P_*/\bar R\) and
\(|Q_x|+|Q_z|\ge2\sqrt{p^\sigma}\) on its support, the triple
contribution is at least \(Qu^3 J/L\), where
\begin{equation}\label{eq:J}
 J=2\sum_\sigma\sqrt{P_\sigma R_\sigma}
       \left(\sqrt{P_\sigma}f(v_1)+\sqrt{R_\sigma}f(v_2)\right)
      \ge4m.
\end{equation}
The last inequality follows from \(P_\sigma,R_\sigma\le1\).

For the cross terms the average product of the two mean factors
is at least \(v_1(a)v_2(b')\), since
\[
 \tfrac12(k_{1,a} l_{2,b'}+l_{1,a} k_{2,b'})
                  \ge \sqrt{k_{1,a}l_{1,a}k_{2,b'}l_{2,b'}} .
\]
In integrating the cross terms, the measure \(R\,d\mathbb P_*\)
is invariant under \((x,y,z,t)\mapsto(z,t,x,y)\) by
\eqref{eq:offkkt}. Thus \(x,y\) and \(z,t\) contributions can be
averaged, as can \(x,t\) and \(z,y\). The corresponding mean
of the two magnitude products at \(a,b'\) is at least
\(\sqrt{p^\sigma(a)r^\sigma(b')}\). Multiplying by the
sector probability gives at least \(p^\sigma(a)r^\sigma(b')\)
including the moment factors. With \(\gamma^2\le1\), the entire
off-diagonal projection is therefore at least
\begin{equation}\label{eq:maskoff}
  Q(u^4+u^3 J/L)+
           \sum_{\sigma,a,b'}p^\sigma(a)r^\sigma(b')H_{a,b'} .
\end{equation}

\emph{Diagonal cost.}
In the diagonal average the two factors for the first pair
are, after removing \(N\),
\(Q_x Q_z+s(Q_x+Q_z)e+s^2,\)
and likewise for the second pair. Conditional on the chosen
sector and choice of weighted pair, the two orientation laws
are independent. The sum of the absolute values of the expected
middle term over all words is \(O(s)\), by the Euclidean mean
bounds preceding Lemma~\ref{lem:paired}. The row and column
means of \(D\) are \(\bar D\). Dropping negative nominal entries,
the diagonal cost is at most
\[
 \sum_{\sigma,a,b'}p^\sigma(a)r^\sigma(b')D_{a,b'}
                   +(2u^2+u^4)\bar D+O(s).
\]
By \eqref{eq:kkt}, \(\gamma^2=1+O(s)\), and
\(d^2-\gamma^2=2\gamma u^2+u^4\), this is bounded above by
\[
 \sum_{\sigma,a,b'}p^\sigma(a)r^\sigma(b')(H_0+H_{a,b'})
                  +O(s+u^2(1-m)).
\]
Subtract it from \eqref{eq:maskoff}. The result is at least
\begin{equation}\label{eq:weakdual}
     Q u^4(1-m)+ Q(u^3/L)(J-4m)-O(s+u^2(1-m)).
\end{equation}
Here \(Qu^4\asymp1\), \(Qu^3/L\asymp B\) and
\(s/B=1/(Tu^2)=O(u^2)\).
If the resulting projection is not strictly positive, we must
have \(1-m=O(s)\) and \(J-4m=O(u^2)\).
The largest \(P_\sigma\) and \(R_\sigma\) are each at least
\(m\), and for \(m\) near one must have the same sign index.
In this sector \eqref{eq:paired} and \eqref{eq:J} give
\(1-\|v_i\|_\infty^2=O(u^4)\) for both profiles.

\emph{Products close to a singleton.}
Use this last sector alone. Let \(a,b'\) be the two profile
maximizers and \(i=(a,b')\). Adjust signs on both members of
each pair to make the four anchor values positive. Put
\begin{gather*}
 p=Q_x(a)Q_z(a),\qquad r_0=Q_y(b')Q_t(b'),\\
 \delta=1-p r_0=o(1),\quad
 t_1^2=P_\sigma-p,\quad t_2^2=R_\sigma-r_0 .
\end{gather*}
Thus \(t_1+t_2=O(u^2)=o(B)\). For pair one let \(z\) be
the unit vector proportional to \(\sqrt{p^\sigma}\) off
its anchor when \(t_1>0\). Use ordinary mean \(e_a\) and
weighted mean \(e_a+z\), with \(e_a\) the coordinate unit vector,
realized by \(\lambda=\xi_a\), \(w=(e_a+z)/\sqrt2\).
For \(t_1=0\) take \(w=e_a\) and \(z=0\).
Use the corresponding rule for pair two. As above, select one
of the pairs by a fair coin. Now the perturbation signs at
both anchors are identically one. \emph{Reverse} the actual
perturbations there, retaining the previous signs to define
\(\omega\). Thus in the off-diagonal expansion replace each
anchor coefficient \(Q_j(i_j)\) by \(Q_j(i_j)-2s\).

Let \(J'\) be half the sum, over the two pairs, of the dot
product of \(z\) with the sum of the absolute values of the
two tables \(Q_j\) in that pair. Then \(J'\ge t_1+t_2\).
Since \(q-2s\ge\gamma q^2\) for \(q\) near one, averaging
opposite cross terms as above shows that the off-diagonal
projection is at least
\[
                 Q u^4+Q(u^3/L)(4\gamma p r_0+J')
                               +p r_0 H_i .
\]
On the diagonal the cost is at most
\begin{align*}
 &p r_0\big(\gamma^2 D_i+(d^2-\gamma^2)\bar D\big)\\
 &\qquad{}+O(sJ'+t_1^2+t_2^2+\delta^2+u^2\delta).
\end{align*}
Indeed the normalized pair value at the first anchor is
\(p-s(Q_x(a)+Q_z(a))+s^2\le\gamma p+s^2\).
Away from it the positive nominal mass is \(t_1^2\) and the
negative mass is at most \(1-p\). The analogous bounds hold
on the other pair. When the two expressions are multiplied,
a product of two negative masses costs at most \(\delta^2\).
The off-anchor linear terms have total expected absolute
mean after summing over words bounded by \(2sJ'\) with the
orientation averaged first. The \(s^2\) terms have constant
row or column mean contribution, with
\(p+r_0-2p r_0=O(\delta)\).
This proves the displayed estimate.

Using \eqref{eq:kkt}, the remaining positive terms
\(Q u^4\delta+Q(u^3/L)J'\) strictly dominate the error
unless \(\delta=0\), since
\(t_1^2+t_2^2\le(t_1+t_2)J'=o(B)J'\).
For \(\delta=0\) this is a positive matched singleton, and
the perturbations give \(W C_i\omega\) exactly.
This proves \eqref{eq:dual} and its strict form.

\subsection{Recovering phases on the diagonal}\label{sec:phase}
\begin{lemma}\label{lem:phase}
Let \(|f_j|=1\) and
\(\eta=\E_*|\prod_j f_j(v_j)-1|^2\).
For all sufficiently large \(n\) there are constants \(\lambda_j\)
of modulus one, with product one, and a function
\(\chi(x)=\prod_{k=1}^n z_k^{x_k}\), \(|z_k|=1\), such that
\[
 \sum_j \E_w |f_j(w)-\lambda_j\chi(w)^{\sigma_j}|^2
             =O(n\eta).
\]
Here \(w\) is a uniform word and
\(\sigma_x=\sigma_y=1,\ \sigma_z=\sigma_t=-1\).
\end{lemma}
\begin{proof}
Remove site \(k\) temporarily. Condition the remaining sites on
at least one exchange. Fix the removed site first to \(0000\)
and then to the pattern with ones at any
\(i\in\{x,y\}\) and \(j\in\{z,t\}\).
Each event has probability bounded below under \(\mathbb P_*\).
Comparing the two products of phases gives
\[
 \E |A_i(v_i)A_j(v_j)-1|^2=O(\eta),
 \quad A_j(w)=f_j(w,1)\overline{f_j(w,0)},
\]
where \((w,b)\) inserts bit \(b\) at the removed site.

The two remaining words have uniform marginals. On mean-zero
functions the norm of their conditional expectation operator
is at most \(31/32\) for large \(n\). Indeed before conditioning
it is a product of binary symmetric channels with correlation
\(2/D_w-1\) or \(1-1/D_w\), as is seen from the six site patterns.
Expanding in Walsh characters bounds the norm by \(15/16\).
The omitted event has probability \(D_w^{1-n}\) and also has
uniform marginals, proving the claimed bound by subtraction.
It follows that
\begin{align*}
  \Re\E A_i A_j
  &\le |\E A_i|\,|\E A_j|
       +\tfrac{31}{32}\sqrt{\Var A_i\Var A_j}\\
  &\le 1-\tfrac1{64}(\Var A_i+\Var A_j).
\end{align*}
For any derivative \(A\) and the nearest unit phase \(z\)
to its mean, \(\E|A-z|^2=2(1-|\E A|)\le2\Var A\).
Thus the four derivatives are within squared mean \(O(\eta)\)
of constants \(z_k^{\sigma_j}\), by propagating the phase of
the first mean along the compared pairs. At a vanishing mean
any phase suffices.

Divide \(f_j\) by \(\chi^{\sigma_j}\). The sum of the mean
squared bit differences is \(O(n\eta)\), hence so is the
variance, by the Walsh expansion. Replace each mean by a nearest
unit phase. Since \(\prod_j\chi(v_j)^{\sigma_j}=1\) on the supply,
uniform marginals give \(|\prod_j\lambda_j-1|^2=O(n\eta)\).
Adjusting one constant makes their product exactly one.
\end{proof}

Give \(i\) law \(\pi_i=b_i/(N^2\bar b)\). For phase functions
\(p_{ij}\) put \(F_i(v)=\prod_j p_{ij}(v_j)\). For any phase
\(H\) on the off-diagonal supply set
\(\eta_0=\E_\pi\E_* |F_i-H|^2\),
\(\eta_2=\E_\pi\sum_j|p_{ij}(i_j)-1|^2\) and
\(\eta_1=\sum_j\E_\pi\E_*[|F_i-H|^2\mid v_j=i_j]\).

\begin{lemma}[Transfers to the diagonal]\label{lem:transfer}
Put
\[
     \nu=\tfrac25\log(2D_w/5)
             +\tfrac35\log\big(3D_w/(5(D_w-1))\big)+1/50 .
\]
Set \(\mu_0=\max(3/10,\nu)\).
Independently keep or replace each of the two anchors of \(i\)
by a uniform word. For each of the four choices, denoting the
resulting words by \(a',b'\),
\begin{equation}\label{eq:transfer}
 \E |F_i(a',b',a',b')-1|^2
       \le C\big(\eta_2+2^{\mu_0 n}\eta_0+2^{\nu n}\eta_1\big)
\end{equation}
for all sufficiently large \(n\), with \(C\) independent of the
phase functions.
\end{lemma}
\begin{proof}
Fix an index with \(\E_*|F_i-H|^2\le\eta_0\) as reference,
write its four functions as \(h_j\), and put \(H_0'=\prod_j h_j\).
Apply Lemma~\ref{lem:phase} to the ratios \(p_{ij}/h_j\).
There are functions
\[
 \widetilde p_{ij}=\lambda_{ij}\chi_i^{\sigma_j}h_j,\qquad
 \prod_j\widetilde p_{ij}(v_j)=H_0'(v)
                  \quad\text{on the supply},
\]
such that the mean squared approximation error, summed over
terminals and averaged over \(\pi\) and a uniform word, is
\(O(n\eta_0)\).

To estimate this approximation at a prescribed anchor, condition
on \(v_j=i_j\). Under \(\mathbb P\) there are three one-site
possibilities with probabilities \(1/(2D_w),1/(2D_w),1-1/D_w\), the last being
an exchange. Further condition on exactly \(\lfloor n/5\rfloor\)
occurrences of \emph{each} of the first two possibilities.
This event already implies an exchange. Its conditional probability
under \(\mathbb P_*\) is at least \(2^{-\nu n}\) for large \(n\).
In fact the exponent of its reciprocal, by the multinomial
formula and Stirling's bounds, tends to \(\nu-1/50\).
Each other terminal is uniform on a Hamming sphere about
\(i_j\) with relative radius tending to \(1/5,4/5\) or \(3/5\).
Its density relative to uniform is at most \(2^{0.29n}\)
for large \(n\), since \(1-h_2(1/5)<0.29\), where \(h_2\)
is binary entropy.

On this event compare \(F_i\) with \(H_0'\) through \(H\),
and replace the other three phases by their approximations.
The first comparison costs \(O(2^{\nu n}(\eta_1+\eta_0))\)
in squared mean because \(i_j\) is uniform under \(\pi\).
The replacements cost \(O(n2^{0.29n}\eta_0)\).
The only remaining difference is the phase at \(i_j\).
Consequently
\[
 \E_\pi\sum_j|\widetilde p_{ij}(i_j)-1|^2
       \le C\big(\eta_2+2^{\mu_0 n}\eta_0+2^{\nu n}\eta_1\big)=:E .
\]
In particular \(f=h_x h_z\) and \(g=h_y h_t\) satisfy
\(\E_\pi |f(a_1)g(a_2)-1|^2=O(E)\).
By \eqref{eq:rows}, the matrix \(b_i/\bar b-1\) has absolute
row and column averages \(o(1)\). Cauchy--Schwarz with these
weights gives conditional expectation norm \(o(1)\) on mean-zero
functions. As in Lemma~\ref{lem:phase}, both variances are
\(O(E)\), so the last estimate also holds for independent uniform
words. The approximating product on every diagonal is \(fg\).
For each terminal the error in returning to \(p_{ij}\) is
controlled either at its anchor by the last estimates, or on
a uniform word by Lemma~\ref{lem:phase}. This proves
\eqref{eq:transfer}.
\end{proof}

\subsection{Worst perturbations of the minimizing list}
\begin{proof}[Completion of the proof of Theorem~\ref{thm:projection}]
Use the singleton list given by \(b\). By separate convexity each entry error may be taken on the
boundary of its disk. Write each
perturbed normalized table as a positive modulus times a phase
\(p_{ij}\). Away from the anchor its modulus is \(u\). At the
anchor write the modulus as \(L(1-s+\delta_{ij})\), with
\(0\le\delta_{ij}\le 2s\). Then
\[
 |p_{ij}(i_j)-1|^2\le C s\delta_{ij},\qquad
    \Delta_i=\sum_j\delta_{ij},\qquad \Delta=\E_\pi\Delta_i.
\]
Indeed if \(|z-1|=s\) and \(|z|=1-s+\delta\), then
\(|z-(1-s)|^2=s(|z|^2-(1-s)^2)\).
Let \(C_i^+\) be the product of the four actual moduli.
Uniformly,
\begin{equation}\label{eq:plus}
  C_i\le C_i^+\le C_i
 \left(1+(1+O(s))\sum_j\delta_{ij}[v_j=i_j]\right).
\end{equation}
All estimates below measure the change from the squared error
of \(\mathcal{C}b\).

On the diagonal the sum of the moduli including the coefficients
is \(1-D+z\), where \(0\le z\le Cs\) by \eqref{eq:plus}.
At \(i\) the increase from its own term alone is at least
\(b_i(1-s)^3\Delta_i\). Since the modulus of a sum does not
exceed the sum of the moduli, the diagonal change is at most
\begin{align}
 &-2\bar b(1-O(s))\E_\pi D_i\Delta_i
     +C s\Delta
     +C u^2(2^{\mu_0 n}\eta_0+2^{\nu n}\eta_1).\label{eq:diagcost}
\end{align}
To verify this, replace \((D-z)^2-D^2\) by
\(-2(1-O(s))Dz\) using \eqref{eq:bounded}. The remaining cost
is at most
\(\bar b\,\E_\pi\E_D C_i^+|1-F_i|^2\), by expanding the square.
Both words equal to their anchors cost \(O(s\Delta)\) in
this expression. For the remaining cases bound each opposite
pair of moduli by \(C(N[v_j=i_j]+u^2)\), taking one terminal
from that pair. Every term with a uniform word carries at least
one factor \(u^2\). Apply Lemma~\ref{lem:transfer}
with \(\eta_2=O(s\Delta)\).

Off the diagonal put \(R^+=\bar b\,\E_\pi C_i^+\).
Choose \(H\) equal to the phase of the perturbed sum, arbitrarily
at a zero. Then \(R^+\) minus its modulus after removing \(W\)
is exactly \((\bar b/2)\E_\pi C_i^+|F_i-H|^2\).
The contribution to the squared norm therefore falls below
\((T^2-1)\E_*(R^+)^2\) by at least
\begin{equation}\label{eq:angularloss}
                      c_1(\eta_0+B\eta_1)
\end{equation}
for some \(c_1>0\). Indeed \(R^+\ge R\asymp1/T\) and
\(C_i^+\ge u^4+u^3 L\gamma\sum_j[v_j=i_j]\).
Each prescribed match has probability \(1/N\) under
\(\mathbb P_*\).

It remains to bound the increase from \(R\) to \(R^+\).
For any fixed terminal \(j\),
\((T^2-1)\E_* R C_i [v_j=i_j]\le H_i+O(B).\)
All cross terms are included in \(H_i\). The constant term
contributes \(O(1/N)\), and all four single-match terms
together contribute \(O(B)\). By \eqref{eq:plus} and
\(R^+\le(1+O(s))R\), the increase in squared norm is at most
\(2\bar b(1+O(s))\E_\pi (H_i+O(B))\Delta_i.\)
On the support of \(\pi\) we have \(D_i=H_0+H_i+o(1)\)
uniformly, with \(H_0\) bounded away from zero and \(H_i=O(1)\).
Adding this estimate to \eqref{eq:diagcost} and subtracting
\eqref{eq:angularloss} gives a nonpositive change for all
large \(n\). Here
\(u^2 2^{\mu_0 n}=o(1),\ u^2 2^{\nu n}=o(B).\)
The first follows from \(G/4>3/10\) and the second,
which requires \(\nu<(3G-4)/8\).
This holds at \(D_w=3\), and the derivative of the difference
of the two sides with respect to \(G\) is
\(5/8-3D_w/(5(D_w-1))<0\) up to \(D_w=16\).
This proves the upper bound and hence the projection formula.
\end{proof}

\begin{corollary}\label{cor:exactbin}
Uniformly for \(a\) in compact subintervals of \((0,\infty)\),
\[
   E_{\rm bin}=F(A+4B)+O(u^2+B^2).
\]
At the exact optimal tolerance \(E_{\rm bin}\) every successful
list with real nominal tables has at least \((1-o(1))N^2\) terms.
\end{corollary}
\begin{proof}
By \eqref{eq:diagkkt} and Jensen, the squared diagonal cost
is at least \((1-d^2\bar b)^2\).
Equation \eqref{eq:offkkt} bounds the squared off-diagonal cost
below by \((T^2-1)c_4^2\bar b^2\). Minimize their sum and use
a constant trial vector for the reverse estimate. For the count,
equality in the lower bound of Theorem~\ref{thm:projection} forces
all nonzero terms of the real list to be matched positive
singletons. At the common test perturbation the output after
multiplication by \(\omega\) is \(\mathcal{C}\widetilde b\), where
\(\widetilde b_i\) is the total coefficient at anchor \(i\).
Uniqueness forces \(\widetilde b=b\). Use \eqref{eq:rows} and
\(\bar b\asymp1\). For complex coefficients the real parts of
the coefficients give the same conclusion about the count.
\end{proof}

\begin{proof}[Proof of the feasibility assertion of Theorem~\ref{thm:law}]
At \(p=y_n+s_0d_n\) with \(s_0\) bounded, direct expansion gives
\(B=(1+o(1))a^3 2^{-\beta n},\ A+4B=a^4+(4-s_0)B+O(B^2).\)
By Corollary~\ref{cor:exactbin}, the optimum equals
\(F(A+4B)+o(B)\), since \(u^2=o(B)\). The derivative of
\(F\) is positive. Comparing \(s_0=4\pm\eta\) for any
fixed \(\eta>0\) and using monotonicity in precision gives
\eqref{eq:width}. The optimum is continuous in \(u\) in this
window by \eqref{eq:qp}, since the minimizing vectors are
uniformly bounded by \eqref{eq:bounded}. Hence there is a
common least precision for the stated alphabets, and the
optimal error there is exactly \(\eps\). The count assertion
follows from Corollary~\ref{cor:exactbin}. The estimates are
uniform on compact tolerance intervals.
\end{proof}

\subsection{A sufficient length for the projection formula}\label{sec:start}
For clarity we give conservative constants in the part of
Theorem~\ref{thm:projection} containing both main examples.
Its conclusions hold throughout
\[
       n\ge2048,\qquad 3\le D_w\le8,\qquad 2^{-12}\le A\le1.
\]
In particular the formula applies at \(n=4096\) to \(w=2\)
at precisions \(813,814\) and to \(w=\sqrt{14}\) at \(1538\).
The count bounds at these lengths do not require this fact.

Here are details for checking the constants. Throughout this
range \(B\le2^{-256},\ u^2/B\le2^{-190},\
s/B=u^2/A\le2^{-800}\), and
\(u^2 2^{\mu_0 n}\le2^{-118},\ u^2 2^{\nu n}\le 2^{-118}B.\)
For the last estimate use
\((3G-4)/8-\nu>0.06\) at \(D_w=3\) and monotonicity
as in the proof. The constant trial \(1/2\) has error below
\(4/5\), giving \(1/8\le\bar b\le2\). Hence
\(TR\ge2^{-15}, H_0\ge2^{-28}\), and \eqref{eq:kkt} gives
\(2^{-29}\le D_i\le1,\ b_i\le2\).
Substitution gives \(TR\le3\) and
\(\E_U H_i\le 2^{16}B^2\) with \(U\) uniform on anchors.
In \eqref{eq:rows} the deviation divided by \(\bar b\)
is less than \(1/4\).

In \eqref{eq:weakdual} the error constant may be \(2^8\).
The expected middle term on each pair costs at most \(4s\)
in absolute sum, and \(1-\gamma^2\le4s\).
As \(Qu^4\ge2^{-28}\) and \(Qu^3/L\ge2^{-16}B\),
failure of strict positivity gives
\(1-m\le2^{37}s,\ J-4m\le2^{24}s/B\).
In the dominant sector both masses exceed \(1/2\).
Thus \(t_1+t_2\le2^{30}s/B\le2^{-140}B\)
and \(\delta\le2(1-m)+t_1^2+t_2^2\le2^{-250}\).
In the last diagonal estimate of Section~\ref{sec:dualmask}
the same constant \(2^8\) suffices by multiplying the two
pair bounds with \(D_i\le1\). The gains strictly dominate
unless \(\delta=0\).

In Lemma~\ref{lem:phase} each comparison event has probability
at least \(1/64\). The squared derivative comparison costs at
most \(2^8\eta\), the variance sum at most \(2^{13}\eta\).
Following at most two compared edges gives squared error
\(2^{16}\eta\) per derivative. The Walsh variance estimate
and the final phase adjustment cost at most \(2^{22}n\eta\)
in total. In Lemma~\ref{lem:transfer} the type probability
is at least \(2^{-n(\nu-1/50)}/(n+1)^2\) by the multinomial
bound, since rounding down moves the type toward its mean.
The sphere density is at most
\((n+1)2^{n(1-h_2(0.1995))}\le2^{0.29n}\).
The reference comparison multiplies the approximation
constant by four. Since \(n\le2^{0.01n}\), summing the
four anchor comparisons with the squared triangle inequality
costs at most \(2^{32}\) times the parentheses in
\eqref{eq:transfer}. The covariance step with norm \(1/4\)
and the final four replacements give \(C=2^{48}\) there.

Finally the multiplier of the sum in \eqref{eq:plus} is
at most \(1+20s\), with \(z\le16s,\ \eta_2\le4s\Delta\).
In \eqref{eq:diagcost} use \(1-2^{34}s\) in the negative
term and \(2^{60}\) for both positive constants. Indeed
the matched product of phases costs at most \(4\eta_2\)
before its modulus factor and the other three terms use
pair moduli at most \(2N[v_j=i_j]+u^2\).
In \eqref{eq:angularloss} take \(c_1=2^{-34}\) by
\(TR\ge2^{-15}\) and \(\bar b\ge1/8\).
The final modulus increase is at most
\(2\bar b(1+64s)\E_\pi(H_i+16B)\Delta_i\).
On positive anchors \(D_i-H_i\ge2^{-29}\).
The starting inequalities make both the net angular and
the net modulus contributions nonpositive.

\section{The optimal support and a binary testing problem}\label{sec:testing}

Let \(U\) be uniform
on pairs of words. Let \(\Pi\) sample the supply under
\(\mathbb P_*\) and then pick a uniformly random cross pair,
with the first word from \(\{x,z\}\). Put \(L_i^*=d\Pi/dU(i)\).
At distance \(j\) its value is
\begin{equation}\label{eq:likelihood}
          L_i^*=\frac{(B_w^j+B_w^{n-j})/2-1}{D_w^n-1},
                     \qquad B_w=1+w^2 .
\end{equation}
Indeed the unconditioned squared weight at a fixed \(x,y\)
is \(B_w^j\), whereas for \(x,t\) it is \(B_w^{n-j}\).
In both cases removing the diagonal subtracts one.

Keep \(G<4\) and \(u=aD_w^{-n/8}\) with \(a>0\) fixed.
Set \(p_w=1/(2D_w)\) and let \(h_2\) denote binary entropy.
Define
\[
 \phi(v)=\begin{cases}v-v^2/4,&0\le v\le2,\\1,&v>2,\end{cases}
\]
and \(t_n=8(T^2-1)c_4 c_2/\gamma^4\sim8 B^2\),
where \(c_4,c_2,d,\gamma\) are as in \eqref{eq:layers}.

\begin{theorem}[Likelihood threshold]\label{thm:testing}
The squared error odds of the optimal real list satisfy
\begin{equation}\label{eq:odds}
  \frac{E_{\rm bin}^2}{1-E_{\rm bin}^2}
  =\frac{(T^2-1)c_4^2}{d^4}
     +\frac{\gamma^4}{d^4}(1+o(1))\,\E_U\phi(t_n L^*) .
\end{equation}
For the minimizing coefficients \(b_i\), one has
\(U(b_i>0)\to1\). The following two limits coincide,
\begin{equation}\label{eq:limitpi}
 \lim_n \Pi(b_i>0)=\lim_n\frac{\E_U\phi(t_n L^*)}{t_n}
 =
 \begin{cases}
 1,&h_2(p_w)>G/4,\\
 1/2,&h_2(p_w)=G/4,\\
 0,&h_2(p_w)<G/4.
 \end{cases}
\end{equation}
There is exactly one equality weight in \(2\le w<\sqrt{30}\).
It is approximately \(2.55116\).
\end{theorem}

Excluding a set \(E\) of pairs incurs testing loss
\(U(E)+t_n\Pi(E^c)\), whose minimum is \(\E_U\min(1,t_n L^*)\).
This gives the order of the correction even when the last limit
vanishes, since \(\frac34\min(1,v)\le\phi(v)\le\min(1,v)\).

\begin{proof}
Write \(b_i=\bar b\,x_i\), where \(x\) is nonnegative,
invariant under the symmetries of Section~\ref{sec:kkt} and
\(\E_U x=1\). Minimize first over \(\bar b\). The diagonal
mean of the unit-scale output is \(d^2\) and its diagonal
variance is \(\gamma^4\E_U(x-1)^2\). By
\eqref{eq:offkkt} the error odds after minimization are the
sum of this variance and the squared off-diagonal norm, divided
by \(d^4\). On removing the first term of \eqref{eq:odds}
and scaling by \(d^4/\gamma^4\), the objective left to minimize
is
\begin{align*}
 &\E_U\big((x-1)^2+t_n L^* x\big)\\
 &\quad+\frac{(T^2-1)c_2^2}{\gamma^4}
   \E_*\left(\sum_{j\in\{x,z\},\,k\in\{y,t\}}
                     x_{v_j,v_k}\right)^2 .
\end{align*}
In the sum \(x_{v_j,v_k}\) denotes a shape coefficient.
Ignore the nonnegative last term and the mean constraint.
Pointwise minimization gives \(x^0=(1-t_n L^*/2)_+\)
and value \(M=\E_U\phi(t_n L^*)\). Restore the mean by adding
\(\Delta=1-\E_U x^0\le M\) everywhere. The first line increases
by at most \(\Delta^2+t_n\Delta\). The second is at most
\(C t_n^2\E_\Pi(x^0+\Delta)\) since \(x^0+\Delta\le2\).
But \(t_n\E_\Pi x^0\le M\) and \(M\le t_n=o(1)\).
This proves the relative estimate \eqref{eq:odds}.

Equation \eqref{eq:rows} gives the assertion for \(U\).
By \eqref{eq:bounded} and \eqref{eq:offkkt},
\(R=c_4\bar b(1+O(B^2))\) uniformly. The normal equations
give \(b_i=(b_*-H_i/\gamma^4)_+\) with
\(b_*=\bar b+O(B^2)\) since \(\E_U H_i=O(B^2)\).
Consequently
\begin{equation}\label{eq:shape}
  b_i/\bar b=\big(1+O(t_n)-(t_n L_i^*/2)(1+O(t_n))\big)_+
\end{equation}
with both errors uniform in \(i\). Thus positivity is
sandwiched between two cutoffs tending to two on \(t_n L^*\).
In total variation the distance under \(\Pi\) differs by
\(O(T^{-2})\) from the equal mixture of \({\rm Bin}(n,p_w)\)
and its reflection. By symmetry use the first binomial.
Its relative distance converges in probability to \(p_w<1/2\).
By \eqref{eq:likelihood},
\[
       n^{-1}\log(t_n L^*)\ \longrightarrow\
             (1-p_w)\log B_w-G-2\beta
                 =G/4-h_2(p_w)
\]
in probability. At equality the centered binomial divided by
its standard deviation converges to a standard normal. On
\(j/n\) near \(p_w\) the logarithm is
\(-(j-np_w)\log B_w+O(1)\), so the probability below
any fixed positive cutoff on \(t_n L^*\) tends to \(1/2\).
These statements also apply to
\(\E_\Pi[\phi(t_n L^*)/(t_n L^*)]\), since the bounded ratio
tends to one at zero and to zero at infinity.
Finally \(h_2(1/(2D_w))\) strictly decreases with \(D_w\)
whereas \(G/4\) increases. The signs at \(3\) and \(16\)
are opposite.
\end{proof}

\begin{corollary}\label{cor:through}
In the range \(h_2(p_w)<G/4\), define the relative Hamming distance
\(q_* =1-\frac{G+2\beta}{\log B_w}\in(p_w,1/2).\)
The correction in \eqref{eq:odds} then has order
\(n^{-1/2}2^{-n(1-h_2(q_*))}.\)
\end{corollary}
\begin{proof}
By symmetry take \(j\le n/2\). The condition \(t_n L^*\ge1\)
ends at \(j=nq_*+O(1)\) by \eqref{eq:likelihood}.
On the left of this cutoff the masses of the uniform
binomial increase by at least a fixed ratio greater than one.
On the right, up to \(n/2\), the likelihood-weighted masses
are comparable to \(t_n\) times the \({\rm Bin}(n,p_w)\)
masses, decreasing by at least a fixed ratio.
The testing error is thus comparable to a single uniform
binomial mass at the cutoff. Apply Stirling's formula.
\end{proof}

\begin{example}[Exact finite support]\label{ex:cut}
At \(n=4096\) the support of the optimizer in
\eqref{eq:qp} is precisely \(k\le d_H(a_1,a_2)\le n-k\),
where \(k=229\) at \((w,p)=(2,814)\) and \(k=686\) at
\((\sqrt{14},1538)\). Indeed, in the range of
Section~\ref{sec:start}, \eqref{eq:offkkt} and
\(\E_U H_i\le2^{16}B^2\) give
\[
  1\le b_*/\bar b\le 1+2^{-200},\qquad
  1\le\frac{R}{\bar b u^4\gamma^2}\le 1+2^{-200}.
\]
For the second bound use \(B/A\le 2^{-244}\).
Thus \(H_i/(\bar b\gamma^4)\) lies between \(Z_j\) and
\((1+2^{-200})Z_j\) at distance \(j\), with
\[
     Z_j=4(1-T^{-2})B^2 L_i^*
        =2^{1-n-6p}(B_w^j+B_w^{n-j}-2).
\]
In both cases \(Z_{k-1}>2,\ Z_k<0.94\) by integer comparison.
Use monotonicity up to \(n/2\). Summing the binomial masses
in the second case gives \(U(b_i=0)<2^{-1432}\) yet
\(\Pi(b_i>0)<2^{-396}\). At the minimum worst error itself
one needs exactly \(N\sum_{j=k}^{n-k}\binom nj\) products
with real nominal tables, by the equality argument in
Corollary~\ref{cor:exactbin}. This count concerns a different
tolerance from the one-percent comparisons.
\end{example}

\section{The cost of a positive precision margin}\label{sec:cost}

We prove the cost formula in Theorem~\ref{thm:law}.
Put \(p=y_n+g,\ h_0=\min(g,1)\), where \(0<g\le C\)
and \(C\) is fixed. Then \(A=a^4 2^{-4g}\) with \(F(a^4)=\eps\),
and
\begin{equation}\label{eq:margin}
        \eps-F(A)\asymp h_0,\qquad
        T u^3\asymp 2^{cn/4}.
\end{equation}

\subsection{A lower bound with a vanishing margin}
We allow nonnegative real tables and arbitrary scalar coefficients.
Take real parts with real perturbations, suppress zero terms,
and normalize the tables to root mean square one. Write the
resulting signed coefficients as \(\theta_i m_i\), \(m_i>0\),
\(\theta_i=\pm1\). Let \(r_{ij}\) denote the mean of normalized
table \(j\) in term \(i\), and put
\(S=\sum_i m_i,\ H=\tfrac14\sum_{i,j}m_i r_{ij}.\)
For a common sign \(\sigma=\pm1\) add \(u s_j\) to the
four normalized tables of term \(i\), using the probability
\begin{equation}\label{eq:signlaw}
    2^{-4}\left(1+\tfrac14\sum_j s_j\right)
                   \left(1+\sigma\theta_i\prod_j s_j\right),
           \qquad s_j\in\{-1,1\}.
\end{equation}
This is nonnegative and sums to one. Each single sign has mean
\(1/4\), every pair has mean zero, and each triple has mean
\(\sigma\theta_i/4\). Take the conditional average of the output
and then the mean square over \(\sigma\).
The even part has diagonal mean at most \(S+uH\) by
Cauchy--Schwarz on opposite pairs. The odd part projects on
\(W/T\) with coefficient \(AS+Tu^3 H\). Consequently
\begin{equation}\label{eq:parity}
   \eps^2\ge (1-S-uH)_+^2+(AS+Tu^3 H)^2.
\end{equation}
Adding \(A\) times the first unsquared term to the second
and using Cauchy--Schwarz gives
\[
   (1-u^2)Tu^3 H\le \eps\sqrt{1+A^2}-A=O(h_0).
\]

To relate \(H\) to the count, split the absolute nominal diagonal
\(|P_D|\) into shares \(d_i=|P_D|\,|P_{i,D}|/\sum_j|P_{j,D}|\),
using zero at a vanishing denominator.
Let \(b_i=\E_D d_i,\ z_i^2=\E_D d_i^2\). Then
\begin{gather*}
 \sum_i b_i\ge1-\eps,\qquad \sum_i z_i^2\le(1+\eps)^2,\\
 b_i\le m_i,\qquad (\E_D\sqrt{d_i})^2\le m_i\prod_j r_{ij}.
\end{gather*}
The last two bounds follow from \(d_i\le|P_{i,D}|\)
and Cauchy--Schwarz within each pair. By H\"older,
\(b_i^3\le(\E_D\sqrt{d_i})^2 z_i^2\).
Put \(H_i=m_i\sum_j r_{ij}/4\).
Comparing arithmetic and geometric means gives
\(H_i\ge b_i^{3/2}z_i^{-1/2}\) when \(z_i>0\). Hence
\begin{equation}\label{eq:shares}
  1-\eps\le\sum_i H_i^{2/3} z_i^{1/3}
        \le H^{2/3}(1+\eps)^{1/3} K^{1/6}.
\end{equation}
Together with \eqref{eq:margin} this proves
\(\log K\ge cn+4\log(1/h_0)-O(1)\).

\subsection{Partitions into products}\label{sec:partitions}
Take \(n=2h\), postponing odd lengths. For a large constant
\(C_0\) aim for
\begin{equation}\label{eq:k}
 k=\left\lceil cn/2+2\log(1/h_0)+C_0\right\rceil,\qquad
                        H=2^k,\quad K=H^2 .
\end{equation}
A rooted tree with \(H^2\) leaves defines \(K\) products with
coefficient one before a common scaling. A node examines
a fresh block of sites, choosing a split into two halves \(I,J\)
before seeing the words on that block. Labels restrict \(x,z\)
to the same affine set on \(I\) and \(y,t\) to the same coset on \(J\).
Additional tests on the opposite words may delete points.
The choices of later splits and affine sets may depend on earlier
labels. The tree specifies fixed full-word tables before the
perturbations are chosen. The labels merely index the products.

We use the following three properties, verified in the two
constructions below.
\begin{enumerate}
\item Before the additional tests, any one word from each
opposite pair determines a unique leaf. One word alone belongs
to \(H\) leaf supports. Each table has root mean square
\(H^{-1/2}\) before deletion.
\item After the tests every product is diagonal, so the nominal
output is the indicator of a subset of the diagonal. Write
\(\delta\) for the fraction missed.
\item With any one table missing, exchanges are confined to
the half of the sites associated to that table along the path,
at most \(h\) sites in total.
\end{enumerate}
An envelope replaces specified tables by their root mean
squares and sums absolute products, before applying powers
of \(u\). Under \(\mathbb P\), sites
are independent, each with no exchange probability \(1/D_w\).
For a given cross pair of surviving words, the path is determined
as the blocks are read. Since the permitted half of each block
is decided before that block is read, the probability of no
exchange outside these halves is at most \(D_w^{-h}\).
The first and third properties therefore bound the norms of
the mixed errors per subset by
\begin{equation}\label{eq:treecosts}
\begin{array}{@{}lr@{}}
 \toprule
  \text{Replacements}&\text{Norm bound}\\
 \midrule
  \text{one}& u H^{-1/2}D_w^{h/2}\\
  \text{one in each pair}&u^2 H^{-1}T\\
  \text{three}&u^3 H^{-1/2}T\\
  \text{four}&u^4T\\
 \bottomrule
\end{array}
\end{equation}
The first and third bounds are \(O(2^{-C_0/2}h_0)\)
and the second is \(O(2^{-C_0}h_0^2)\).

For replacement of a complete pair, say \(x,z\), let
\(Z(y,t)\) count the leaves consistent with both remaining
words before deletion. The squared norm bound becomes
\begin{equation}\label{eq:opposite}
        u^4 H^{-2}T^2\E_{\mathbb P} Z^2
             \asymp D_w^h 4^{-k}\E_{\mathbb P} Z^2 .
\end{equation}
Here the two surviving words need not determine a path.
Controlling the second moment of their multiplicity is the main
purpose of the random tree.

\subsection{A pair of coupled labels}\label{sec:field}
First suppose \(k\le h\). Put
\(r=h-k,\ m=\lceil 4\log(1/h_0)+2C_0\rceil,\ l=k-m.\)
Then \(l>2r\) for all large \(n\), since
\(3c/2-1>0\). In each half start with \(r\) free positions.
Group \(2m\) further sites into ordered physical pairs.
At each node choose independently and fairly which site in
the next pair belongs to \(I\) and which to \(J\).
Choose independent uniform rows \(F,G'\) of length \(r\)
over \(\mathbb F_2\). Branch on the two bits
\[
     x_{I,\rm new}+F x_{I,\rm free},\qquad
     y_{J,\rm new}+G' y_{J,\rm free}
\]
computed modulo two. Impose the first label also on \(z\)
and the second on \(t\).

On the last \(l\) positions of each half, use one block of two
coupled labels. Identify length \(l\) words with the field
\(\mathbb F_{2^l}\) in a polynomial basis. For a free word \(v\)
let \(B_0(v)\) be its polynomial of degree less than \(r\),
and put \(A_0(v)=X_0 B_0(v)\), where \(X_0\) is the basis
indeterminate. Both maps are binary linear and injective.
For any \(v,w'\), \(A_0(v)B_0(w')\ne1\) since the product
has zero constant coefficient and degree less than \(l\).
Use fresh independent uniform binary matrices \(F_0,G_0\)
of size \(l\) by \(r\) and branch on all label pairs
\((a,b)\) in the field. For \(v=x_{I,\rm free}\),
\(w'=y_{J,\rm free}\) impose
\begin{align}
  a &= x_{I,\rm last}+F_0 v + b A_0(v),\notag\\
  b &= y_{J,\rm last}+G_0 w' + a B_0(w') .\label{eq:coupled}
\end{align}
Use the first constraint also for \(z\) and the second for \(t\).
For fixed words the system has determinant
\(1-A_0(v)B_0(w')\ne0\). For fixed labels the two checks
are separate affine graph conditions. Thus each cross pair
determines precisely one leaf, each single word admits \(H\)
leaves, and every constrained half-word set has size \(2^r\).

On a path write \(A\) for the affine graph on \(I\) and
\(C\) for its difference space. Require each of \(y,t\) on
\(I\) to avoid agreement with any word of \(A\) on the entire
support of any nonzero \(d\in C\). Do the corresponding test
on \(J\) for \(x,z\). If two constrained words differ then
each opposite word agrees with one of them throughout the
difference support, by the binary sum relation. Thus either
surviving opposite test rules out the difference.
This proves all three properties of the construction.

For a fixed path the probability of its labels on a uniform
diagonal is \(4^{-k}\) for every realization of the splits
and matrices. The unchecked opposite half-words are uniform
conditional on the path. For a fixed nonzero free difference
\(v\), its \(k\) further difference bits are independent fair
bits over the construction, since the term involving a fixed
label in \eqref{eq:coupled} only translates the matrix output.
Summing over free differences, \(2^r\) possible anchors and
both halves gives
\begin{align}
 \E\delta
 &\le 2\cdot2^r\sum_{v\ne0}2^{-|v|}(3/4)^k
 \le 2\cdot4^r (3/4)^h
 \le 2^{1-2C_0} h_0^4 .\label{eq:graphmiss}
\end{align}
Here \(|v|\) is Hamming weight and \(D_w\ge3\) in the last step.

\subsection{Counting the paths shared by two words}\label{sec:pathcount}
For \eqref{eq:opposite} fix \(y,t\) different on the free
positions of \(J\). At any reached node of the first \(m\)
levels their next labels agree with probability \(1/2\),
independently at distinct nodes, by the fresh row \(G'\).
With two or zero children equally likely, conditioning on each
generation gives mean one and second moment \(m+1\).
The last block leaves exactly one child per surviving node.
Indeed subtracting the two versions of the second equation
in \eqref{eq:coupled} determines \(a\) uniquely by injectivity
of \(B_0\), and then either equation for the second label
determines \(b\). Thus this case contributes at most
\(O(2^{-2C_0}(m+1)h_0^4) =O((1+C_0)2^{-2C_0}h_0^2)\)
to the expectation of \eqref{eq:opposite}.
Continuing the earlier rule would give the factor \(k+1\).

If \(y,t\) agree on the free positions, put \(p_*=1/D_w\).
In each of the first \(m\) physical pairs the probability of
a successful node conditional on the input is the fraction
\(P\) of its two sites where \(y,t\) agree. Over inputs
\(\E P=p_*,\ 4\E P^2=2p_*(1+p_*)=:q_*\).
For \(j\) levels the mean path count conditional on the input
is the product of the \(2P\)'s, so its squared mean averaged
over inputs is \(q_*^j\). Conditional on success the two
subtrees are independent given the input. The unconditional
second moment therefore satisfies
\[
  M_0=1,\qquad M_j=2p_* M_{j-1}+2p_* q_*^{j-1},
                    \qquad M_j\le D_w q_*^j .
\]
The last block requires agreement at all \(l\) positions
of \(J\) and then admits \(2^l\) children. Including the free
positions the agreement probability is \(D_w^{-r-l}\).
The contribution to \eqref{eq:opposite} is at most
\[
       O\big(D_w^h4^{-k}D_w^{-r-l}4^l q_*^m\big)
       =O\big(((1+p_*)/2)^m\big)=O(2^{-C_0}h_0^2).
\]
The argument for the other opposite pair is identical.

For \(h<k\le n\), start with \(d_0=2(k-h)\) doubly fixed
sites and branch on the two full labels there.
On the remaining \(f=n-k\) physical pairs use the preceding
random splits with no free positions and no deletion.
There are \(d_0+f=k\) label bits per opposite pair. The survivors
must agree throughout the initial sites, then at most \(2^{d_0}\)
subtrees contribute. Cauchy--Schwarz bounds their second moment
by \(4^{d_0} M_f\). Thus \eqref{eq:opposite} is
\[
      O(D_w^{h-d_0}4^{-f}q_*^f)
             =O\big(D_w^{-h}((D_w+1)/2)^f\big)=o(h_0^2).
\]
For the last estimate divide by \(h_0^2\) using \eqref{eq:k}.
The resulting bound increases with \(f\le h\) and at \(f=h\)
has exponential factor \(((1+1/D_w)/\sqrt{D_w})^h\).

\begin{proof}[Completion of the cost formula]
For \(k>n\) the claimed bound allows \(4^n\) terms, enough
by Theorem~\ref{thm:projection} whenever feasible.
Otherwise scale by \(b=(1+A^2)^{-1}\).
On the diagonal the fourth-order term has norm at most \(bu^4\).
Elsewhere it has norm at most \(bA\) and is orthogonal to
the nominal error. Before adding the other terms, the root mean
square over the construction of the worst error is at most
\(\sqrt{F(A)^2+(2b-b^2)\E\delta}+b u^4.\)
Here \(u^4=o(h_0)\), since \(k\le n\) implies
\(h_0\gtrsim 2^{-\beta n}\) and \(\beta<G/4\).
Adding the other envelopes in root mean square by
\eqref{eq:treecosts} and the preceding bounds gives at most
\(F(A)+O(2^{-C_0/2}h_0)+o(h_0),\)
with constants in the first remainder independent of \(C_0\).
For odd \(n\) append the two one-site products of
Section~\ref{sec:channel} to the construction on \(n-1\) sites.
Each proper-subset envelope gains at most a constant factor.
The full envelope is bounded by \(W\).
Use the \(n\)-site radius and \(A\) throughout.
If the prefix requires too many labels, the singleton optimum
again fits the stated bound.
Choosing \(C_0\) sufficiently large gives success for some
deterministic list by \eqref{eq:margin}.
\end{proof}

\subsection{The count to relative precision at high weights}\label{sec:profile}
For \(s\ge4\) let
\begin{equation}\label{eq:profile}
 \Phi(s)=\inf\left\{\E\frac1{ij}:
           \E\,2(\sqrt i+\sqrt j)\le s\right\},
\end{equation}
over finite mixtures of positive integer pairs, and put
\(\Phi(s)=1\) for \(s<4\).
Its graph on \([4,\infty)\) joins the points
\((2(\sqrt i+\sqrt j),1/(ij))\) for \((i,j)=(m,m),(m,m+1)\),
\(m=1,2,\ldots\), in order. Indeed minimize
\(1/(ij)+t(\sqrt i+\sqrt j)\) for \(t>0\). If \(j\ge i+2\),
comparison with \((i,j-1)\) requires
\(t\le(\sqrt j+\sqrt{j-1})/(ij(j-1))\).
But then \((i+1,j-1)\) is strictly better, since
\((\sqrt x+\sqrt{x-1})/x\) decreases for \(x\ge2\).
The two successive slopes from \((m,m)\) to \((m+1,m+1)\)
are \(-(\sqrt m+\sqrt{m+1})/(2m(m+1)k)\) for
\(k=m,m+1\), strictly increasing also across blocks.
In particular \(\Phi\) is continuous and
\(\Phi(s)\sim(4/s)^4\) at infinity.

\begin{theorem}\label{thm:profile}
Let \(3\le G<4\), \(p=y_n+g\ge p_n^\circ\) and \(g\le n/1000\).
With \(a\) as in \eqref{eq:parameters}, put
\begin{equation}\label{eq:resource}
 s=\frac1B\max_{1\le R\le\sqrt{1+a^8}}
      \sqrt R\,\big(\sqrt{1+a^8-R^2}-A\big).
\end{equation}
For either masks or nonnegative tables the least number of
products is \((1+o(1))N^2\Phi(s)\).
The maximum occurs at \(R=1\) precisely if
\(a^4(a^4-A)\le2\), in particular for \(\eps\le\sqrt{2/3}\).
If \(g\to0\) then \(s\sim g/d_n\). For \(g/d_n\) tending
to a finite limit strictly below or strictly above \(2+2\sqrt2\),
the cost is eventually \(2n\) or at most \(2n-1\), respectively.
\end{theorem}
\begin{proof}
Take real parts as in Section~\ref{sec:cost}. Keep the \(M\)
largest entries of each unit vector \(Q_{ij}\), writing
\(Q'_{ij}\) for the restriction and \(Z=\sum_i m_i\sum_j\|Q'_{ij}\|_1\).
Each other terminal observes the given word, up to complementation,
with crossover at most \(1/D_w\). Around each of the selected
words form the corresponding Hamming ball of radius \(l\) at
each of the other terminals. In each term compare all positive
errors with errors negative on the union of the local balls,
positive elsewhere except at \(x\), which is always negative.
Reverse the two assignments at a negative coefficient.

Every replacement subset contributes nonnegatively to half
the difference, since the first sign is \(+1\) before reversal.
Outside all balls the fourth-order difference is maximal.
Given a selected survivor all three other errors are negative
except on an event of probability at most \(e_1\), where
\[
 e_0=12M2^{-n}\sum_{j=0}^l\binom nj,\qquad
 e_1=3\Pr\{{\rm Bin}(n,1/D_w)>l\}.
\]
Projection on \(W/T\) thus gives at least
\begin{equation}\label{eq:gated}
                   J=(1-e_0)AS+(1-e_1)BZ .
\end{equation}
For another test take constant signs in each term, all
\(\operatorname{sign}(c_i)\) versus all \(-\operatorname{sign}(c_i)\).
Half the difference retains only nonnegative singles and triples.
Projecting just the triples gives \(4Tu^3 H\le\eps\) with
\(H\) from \eqref{eq:parity}. Hence deletion loses absolute
diagonal mass at most
\(e_2=4H\sqrt{N/M}\le\eps\sqrt{N/M}/(Tu^3)\),
since \(\|Q-Q'\|_2\le\|Q\|_1/\sqrt M\).

Take \(M=\lceil2^{0.27n}\rceil,\ l=\lfloor0.14n\rfloor\).
Then \(e_0=o(B),e_1=o(1),e_2=o(1)\), since
\(1-h_2(0.14)>0.27+1/8+0.003\) and
\(G/8-0.003>(1-0.27)/2\).
Let \(D\) be the diagonal of the average of the two outputs,
\(m=\E_D|D|\ge1-\eps\), \(R=(\E_D |D|^2)^{1/2}/m\ge1\).
The change from the nominal diagonal in \(L^1\) is
\(O(uH+u^2S)=o(B)\) since \(S\le\eps/A\).
Hence \(S\ge m-o(B)\). The parallelogram law gives
\(1-2m+m^2R^2+J^2\le\eps^2\).
Maximizing the possible \(J^2/m^2\) in \(m\) yields
\(J/m\le\sqrt{1+a^8-R^2}\), so
\begin{equation}\label{eq:profilebudget}
                     Z\le (1+o(1))m s/\sqrt R .
\end{equation}
Here \(s\gtrsim1\) by \eqref{eq:width}. The assertion about
the maximum in \eqref{eq:resource} follows by differentiation.
If \(s\to\infty\), assign shares as in \eqref{eq:shares}
to the pointwise minimum of \(|D|\) and the sum of absolute
restricted nominal terms. Their total mass is \(m-o(1)\)
and their summed second moments are at most \(m^2R^2\).
Thus \(Z\ge(4-o(1))Lm K^{-1/4}/\sqrt R\), as required.

For bounded \(s\), \(g\to0\), so \(s\sim g/d_n\).
Keeping the full nominal loss in \eqref{eq:fourth}
gives \(S,m\to b=1-\eps^2\). The nominal
diagonal tends to \(b\) in \(L^2\), and the total negative
mass vanishes. Keep only positive coefficients in the restricted
diagonal. Their mass tends to \(b\).
Each retained product gives a mass \(\mu_i\) times a product
of probability vectors \(v_i,w_i\) on the two words.
By arithmetic-geometric means,
\[
 Z\ge2\sum_i\mu_i\left(\sum_a\sqrt{v_i(a)}
                             +\sum_a\sqrt{w_i(a)}\right).
\]
Decompose each decreasing rearrangement \(v\) into uniform
initial segments of length \(j\) with probabilities
\(j(v_j-v_{j+1})\), setting \(v_{N+1}=0\).
Then \(\E(1/j)=\max v\), and \(\E\sqrt j\le\sum\sqrt{v_j}\)
by concavity. Take the two decompositions independently.
Moreover
\(\sum_i\mu_i \max v_i\max w_i\le b K/N^2+o(1).\)
Indeed group the maxima by diagonal point. The sum of positive
terms after restriction tends to \(b\) in \(L^1\), so its mass
on any \(K\) points is at most \(b K/N^2+o(1)\).
Use mixture weights proportional
to \(\mu_i\) in \eqref{eq:profile}, then apply
\eqref{eq:profilebudget}, \(R\ge1\) and continuity.

For achievability pass to a subsequence with \(s\to s_*\)
and \(g\) converging in \([0,\infty]\).
Let \(R\) maximize \eqref{eq:resource} and put \(\rho=R^{-2}\).
At \(s_*=4\) use the singleton optimum. For \(4<s_*<\infty\)
we have \(\rho=1\). Choose a fixed finite mixture of mean cost
strictly below \(s_*\) approaching \(\Phi(s_*)\). For
\(s_*=\infty\) take square cells of side
\(\lfloor((1-\eta)s/(4\sqrt R))^2\rfloor\) with fixed
small \(\eta>0\).

Reserve disjoint free sets of
\(f=\lceil2\beta n+6g+\sqrt n\rceil\) sites per pair and fix
each word outside its free set. Allocate the resulting squares
of side \(2^f\) in the chosen proportions. Tile each by
the indicated \(i\) by \(j\) cells, shortening boundary cells.
The largest side is \(O(s^2)=o(2^f)\).
For square cells with \(\rho<1\), keep a fraction
\(\rho+o(1)\) in every row and column by taking consecutive
cyclic offsets of the cell indices. Consequently the relative
rounding loss vanishes, and in the unbounded case the count
is asymptotic to \(N^2(4/s)^4/(1-\eta)^4\).
Each cell uses its row mask on \(x,z\) and column mask on \(y,t\).

If \(g\) stays bounded below, discard outer squares with
relative distance outside \([0.4,0.6]\) on the \(n-2f\ge0.48n\)
doubly fixed sites, losing exponentially little mass.
Use coefficient \(b/\rho\) with \(b=1-\eps^2\).
Put \(g_0=\min(g,1)\asymp Bs\).
The single and complete-pair norms are \(O(usD_w^{f/2}/L)\)
and \(O(u^2D_w^{f/2})\), both \(o(g_0)\).
Indeed, dividing by \(g_0\asymp Bs\) gives exponent at most
\(-G(G-2)/8+(3G+2)/1000+o(1)\) for singles; for complete pairs,
\(g_0\gtrsim 2^{-\beta n}\) adds at most \(\beta=(4-G)/8\),
leaving exponent at most
\(-(G^2-G-4)/8+(3G-2)/1000+o(1)\le -1/4+(3G-2)/1000+o(1)<0\).
A cross pair determines one cell, giving \(O(u^2T s^2/N)
=O(g_0^2/A)\), which is \(o(g_0)\) if \(g\to0\).
Otherwise the distance band gains at least
\(\exp(-0.48n(0.4-1/16)^2)\) in norm, absorbing \(1/A\).

The nominal squared loss is \(1-2b+b^2R^2+o(g_0)\),
exact without a remainder when \(g\to0\).
The fourth envelope is at most \(b(1+o(1))AW/T\),
again exact when \(g\to0\). For bounded \(s\) the triple
envelopes sum to \(b(BW/T)V_0\), with \(V_0=O(s)\)
and \(\E_{\mathbb P}V_0\) equal to the area-weighted mean
cost of the cells. For instance, at survivor \(x\) sum
\(\sqrt i\,j/N\) over cells containing its row.
Thus their squared effect beyond the linear term is \(o(g_0)\).
For \(s\to\infty\) the row and column fractions bound the
triple sum pointwise by
\(b(1-\eta+o(1))BsW/(T\sqrt R)\).
All these envelopes are negligible on the diagonal.
In both cases the strict cost margin gives squared error below
\(1-2b+b^2(R^2+(A+Bs/\sqrt R)^2)=\eps^2\).
Let the mixture approach its infimum or let \(\eta\downarrow0\).
\end{proof}

\section{Why signs reduce the number of products}\label{sec:signs}

\subsection{Random signs on free sites}
Write \(\mathbb P_f\) for the squared-supply probability on
\(f\) sites and let \(\xi(x)\) be independent fair signs.
\begin{lemma}\label{lem:signmatrix}
For \(d=1/D_w,\ \vartheta=(1+\sqrt{d^2+(1-d)^2})/2\),
\[
 \E_\xi\sup_{|a|,|b|,|c|\le1}
 \left|\E_{\mathbb P_f}\xi(x)a(y)b(z)c(t)\right|
                  \le 4\vartheta^f .
\]
The functions may be complex. Any one terminal may replace \(x\).
\end{lemma}
\begin{proof}
Condition on \(z\). At each site start with
\(x=t=1-z,\ y=z\), the exchange pattern. Choose \(y\)
or \(t\) by a fair coin. With independent probability \(d\)
flip \(x\) and the chosen bit. This gives each of the two
diagonal alternatives probability \(d/2\), as required.
After fixing all the coins, the random flip bits split into
two independent groups of sizes \(p,q\), with laws \(u,v\).
The words \(y,t\) depend on their respective groups, and
the two groups together index \(x\) bijectively.
Thus \(\xi(x)\) gives a matrix of independent signs.

For probability vectors \(u,v\) and such a matrix,
\[
 \E\max_{a_i,c_j=\pm1}\sum_{ij}\xi_{ij}u_i v_j a_i c_j
                         \le\|u\|_2+\|v\|_2.
\]
Indeed replace the signs by independent standard Gaussians.
Conditional Jensen given their signs loses at most the factor
\(\sqrt{\pi/2}\). By the Sudakov--Fernique comparison
\cite{Chatterjee} the Gaussian maximum is bounded in expectation
by that of
\(\|v\|_2\sum_i g_i u_i a_i+\|u\|_2\sum_j g'_j v_j c_j\)
with independent standard Gaussians. The increment condition
is \((a_i c_j-a'_i c'_j)^2\le(a_i-a'_i)^2+(c_j-c'_j)^2\).
The expected comparison maximum equals
\(\sqrt{2/\pi}(\|u\|_2+\|v\|_2)\).
Complex choices cost at most a factor two. After maximizing
over the first vector one sums absolute row values, and can
bound the real and imaginary parts separately.
Finally \(\|u\|_2=(2\vartheta-1)^p\), and similarly for \(q\).
Averaging the two binomial marginals proves the claim.
The remaining terminals follow by symmetry.
\end{proof}

\subsection{A block with two useful second moments}\label{sec:block}
Put \(q=w^2/2\in[2,3]\), so \(D_w=1+q\), and
\(\rho=(2-G)/4+0.003<0.107\).
Consider a block of even length \(d'=2h'\), with
\(m=\lfloor 2\rho d'\rfloor,\ 0\le r\le (\rho-0.0002)d'.\)
Write \(k'=h'-r,\ H'=2^{k'}\).
Randomly permute the sites and use the repeated-code construction
of \eqref{eq:exactcos} on \(m\) disjoint pairs per half. Extend
each repeated codeword by zeros on the \(h'-2m\) unused sites.
The opposite-word tests still refer only to the repeated sites.
Use one child for each of the \((H')^2\) coset pairs.
The same difference argument gives the three properties in
Section~\ref{sec:partitions}. Since \(m/2-r\) is linear in
\(d'\), splitting the sum in \eqref{eq:exactcos} halfway between
\(r\) and \(m/2\) and applying the exponential binomial bound
gives an exponentially small expected deletion fraction.

When \(x,z\) are replaced, the envelope in child \(l\) before
deletions is \(Z_l=W_{\rm block}/H'\) if \(y_J,t_J\) have its
label and zero otherwise.
For some absolute \(\kappa>0\) we claim
\begin{equation}\label{eq:two}
 \max\left\{\norm{\E\sum_l Z_l}^2,\quad
                  \E\sum_l\norm{Z_l}^2\right\}
          \le D_w^{h'}2^{-\kappa d'}
\end{equation}
for all large \(d'\). These two quantities differ from
\(\E\norm{\sum_l Z_l}^2\), which need not have this bound.

To prove \eqref{eq:two}, the difference \(y\oplus t\) must
lie in a space arbitrary on \(I\) and equal to a repeated
codeword on \(J\). Its expected weight enumerator is bounded
coefficientwise by
\[
 P(t)=\sum_j P_jt^j
    =(1+t)^{h'}\big(1+2^{r-m}(1+t^2)^m\big).
\]
Indeed use the membership probability above and include the
zero codeword. After permutation a given difference of weight
\(j\) is allowed with probability at most \(P_j/\binom{d'}j\).
For an allowed difference exactly \(H'\) children contribute.
Each specified difference has total normalized squared weight
\(q^j\). Thus the two left sides in \eqref{eq:two} are bounded
respectively by
\begin{equation}\label{eq:enum}
          \sum_j\frac{q^j P_j^2}{\binom{d'}j},
                      \qquad P(q)/H'.
\end{equation}
The second bound divided by \(D_w^{h'}\) decays exponentially
since \(2\rho+2\rho\log((1+q^2)/2)<1/2\).
The left side decreases with \(q\). Indeed its derivative times
\(4(1+q)\ln2\) is
\[
 -2-2\log((1+q^2)/2)+8\rho\,\frac{2q(1+q)}{1+q^2}<0
\]
using \(2q(1+q)/(1+q^2)\le3\).
At \(q=2\) use \(0.214+0.214\log(5/2)<1/2\).

For the first, take \(t^2/q=j/(d'-j)\), with limiting values
at the endpoints. The \(j\)-th term of \((1+t^2/q)^{d'}\)
is maximal. The sum in \eqref{eq:enum} is therefore at most
\((d'+1)^2\sup_{t\ge0}\frac{P(t)^2}{(1+t^2/q)^{d'}}.\)
On squaring the summands of \(P\) separately and dividing
by \(D_w^{h'}\), the exponential bases to check are
\[
 \frac{f_q(t)}{\sqrt{1+q}},\qquad
 g_q(t)=\frac{f_q(t)}{\sqrt{1+q}}\,2^{2\rho}
             \left(\frac{1+t^2}{2}\right)^{4\rho},
 \]
where \(f_q(t)=(1+t)/(1+t^2/q)\).
Rounding \(m\) costs a constant factor. As
\(\max f_q=(1+\sqrt{1+q})/2\), the first base is bounded
by \((1+1/\sqrt3)/2\), still below one after multiplication
by \(2^{0.214}\). This handles \(g_q(t)\) for \(t\le1\).
For \(t\ge1\),
\[
 (1+q)\frac{\partial\ln g_q(t)}{\partial q}
  =\frac{(1+q)t^2}{q(q+t^2)}-1-\log((1+t^2)/2)\le0 .
\]
Indeed the fraction is at most one up to \(t=2\), and at
most \(3/2\) thereafter. Thus for \(t\ge1\) it suffices to check
at \(q=2\) that
\(\sup_{t\ge1} 2^{-107/500} f_2(t)(1+t^2)^{107/250}<\sqrt3.\)
The derivative in the second test has the sign of
\(250-36t+339t^2-143t^3-18t^4\).
After the shift \(t=1+s\) there is one sign change, and
the signs at \(2.09,2.10\) are opposite. Bounding the numerator
at \(2.10\) and the denominator at \(2.09\) yields
\[
       2^{-107/500}\frac{3.10(1+2.10^2)^{107/250}}{1+2.09^2/2}
                   <\sqrt3 ,
\]
an integer comparison after raising to power \(500\).
This proves \eqref{eq:two} for either complete pair.

\subsection{Independent choices after a split}\label{sec:diverge}
Use a fixed number \(b_0>4/\kappa\) of consecutive even blocks
of lengths \(d_j\) differing by at most two. At each node of
level \(j\) choose the entire preceding block construction
independently. Write \(H_j=2^{k_j}\) for its number of labels
per opposite pair. The number of leaves is \(4^{\sum k_j}\).
For each complete pair, the expected squared norm of its
unscaled envelope over the whole tree is at most
\begin{equation}\label{eq:splitsecond}
 \left(1+\sum_{j=1}^{b_0} H_j^2\right)
             \prod_{j=1}^{b_0} D_w^{d_j/2}2^{-\kappa d_j}.
\end{equation}
Indeed expand the square over two paths. Before their first
different child use the sum of squared norms in \eqref{eq:two}.
At their first split use
\(\E\norm{\sum_l Z_l}^2\le H_j^2\E\sum_l\norm{Z_l}^2\)
by Cauchy--Schwarz and nonnegativity. Subsequently the choices
are independent at the two nodes even when their later labels
coincide, so use the squared norm of the mean in \eqref{eq:two}.
Normalized inner products factor across blocks. Identical paths
use the second bound throughout. This gives \eqref{eq:splitsecond}.
As \(H_j^2\le 2^{d_j}\), the prefactor consumes at most half
the exponential saving at large lengths. The expected diagonal
loss is exponentially small by the union bound over levels,
since unused input blocks are fresh conditional on the past.

\subsection{Signed masks}\label{sec:signedbuild}
\begin{theorem}\label{thm:signs}
For \(G<4\) there are constants \(\lambda,\sigma>0\)
depending only on \(w\) such that for every fixed
\(0<\eps<1\) and \(C>0\), uniformly for
\(2^{-\lambda n}\le g\le C\), tables in \(\{0,1,-1\}\)
with a common positive coefficient achieve
\begin{equation}\label{eq:signrate}
       b_n^{\pm}(y_n+g)\le (c-\sigma)n+O(1).
\end{equation}
For \(G\le2\) we may take \(\sigma=1/1000\).
This holds against complex perturbations.
\end{theorem}
\begin{proof}
Suppose first \(G\le2\) and \(n\) even. Set \(\sigma=1/1000\). Reserve
two disjoint sets of \(f=\lfloor n/100\rfloor\) sites each.
On the first set fix \(y,t\) to a common label and leave \(x,z\)
free. Reverse the roles on the second set. Use all \(4^f\)
label pairs, independently of the tree on the remaining \(n-2f\)
sites. There use the construction of
Section~\ref{sec:diverge}, with
\[
       k_j=\left\lceil d_j
           \frac{(c-\sigma)n/2-f}{n-2f}\right\rceil,\qquad
       k=f+\sum_j k_j,\quad H=2^k.
\]
The free dimension divided by the block length tends to
\((1-c+\sigma)/1.96<\rho-0.0002\).
This last inequality follows at \(G=\log3\) by substitution,
and the difference of the two sides decreases with \(G\).
Thus \(2k=(c-\sigma)n+O(1)\).

On the unused sites of half \(I\) of each tree block the
constrained words are fixed. Require each of \(y,t\) to have
relative distance in \([0.45,0.55]\) to that fixed word there,
and do the analogous test on \(J\).
At least \(0.072d_j\) sites per half are unused.
These additional tests remove an exponentially small expected
fraction of the uniform diagonal. They leave the reserved
sets untouched.

Here and below all bounds on absolute values ignore signs except
for the triple estimate. The complete-pair envelopes still have
exponentially small squared norms in expectation after multiplication
by \(u^4\), by \eqref{eq:splitsecond}. Indeed on the reserved
sites their unscaled squared norms are \(D_w^f\), since one set
has no exchanges and the other set is free.

For a single replacement, exchanges remain confined to one half.
On its unused sites each exchange changes the distance to
the surviving fixed word in the same direction. Both distances
lie in the band, so at most a fraction \(0.10\) of those sites
exchange. Under the squared-supply law the exchange probability
is at least \(2/3\), independently of the other half. For a cross
replacement the two surviving words meet the band on the unused
sites of both halves, whereas their per-site mismatch probability
is at most \(1/6\) or at least \(5/6\). In either case, on each block these
conditions improve the squared bounds of \eqref{eq:treecosts}
by a factor at most \(2^{-d_j/100}\) for large \(d_j\).
For instance, the one-sided binomial bound for a deviation
\(t\) on \(m'\) sites is \(\exp(-2m't^2)\), and even on
one set \(2(0.072)(0.45-1/6)^2>(\ln2)/100\).
This estimate applies conditionally on previous blocks.
As \(2k=(c-\sigma)n+O(1)\), the uncorrected squared bounds
grow at most as \(O(2^{\sigma n})\), so the corrected bounds
decay exponentially.

For each leaf independently, multiply both \(x,z\) masks by
the same random sign function on their free reserved positions,
and likewise for \(y,t\) on the other reserved set.
This preserves the nominal output.
With \(x\) surviving, expand the squared norm conditionally
on all but its \(f\) free sites. The unsigned mask is constant
there. At most \(H\) leaves contribute. After factoring out
\(u^6H^{-3}T^2\), any two distinct leaves give independent
signs across free words times three functions bounded by one
in modulus. These may depend on the signs, so we take the
supremum separately for each pair before averaging.
Lemma~\ref{lem:signmatrix} bounds the expectation of the worst
squared norm by
\begin{equation}\label{eq:triplesigned}
   u^6 H^{-3}T^2\big(H+4\vartheta^f H^2\big).
\end{equation}
This is exponentially small because
\(-\log\vartheta>0.05\) for \(D_w\le4\) and
\(0.05/100=\sigma/2\).
The same bound holds for each surviving terminal.

For \(2<G<4\) take \(k=\lceil(c-\sigma)n/2\rceil\)
with \(\sigma>0\) sufficiently small, so \(k>n/2\).
Use \(n-k\) free sites per pair as in the reserved sets above
and fix both opposite pairs on the other \(2k-n\) sites.
No tree is needed. Keep only labels having relative distance
in \([0.45,0.55]\) on the doubly fixed sites.
At \(\sigma=0\) the exponents for a single error and for a
complete pair are strictly negative. Indeed their bounds are
\(u 2^{-k/2}D_w^{(n-k)/2}\) and \(u^2D_w^{(n-k)/2}\),
with \(n-k<n/2\). The cross bound is exponentially small
by the distance band on \(2k-n\) sites. The triple bound
\eqref{eq:triplesigned} with \(f=n-k\) is also exponentially
small at \(\sigma=0\). By continuity all strict margins
persist for sufficiently small positive \(\sigma\).

Scale by \(1/(1+A^2)\). As in the proof of the cost formula,
the expected diagonal loss and every proper-subset contribution
are exponentially small, while the fourth-order envelope remains
\(u^4 W\) before scaling. Thus the worst error of some list
is at most \(F(A)+O(2^{-\lambda' n})\) with some
\(\lambda'>0\). The odd-site extension is unchanged. Take any
sufficiently small \(0<\lambda<\lambda'\) and use
\eqref{eq:margin}.
\end{proof}

\subsection{Exponentially small precision margins}
\begin{theorem}\label{thm:interior}
Let \(G<4\) and \(g_n=2^{-\lambda n+o(n)}\) with
\(0<\lambda<\beta\). There is \(\sigma>0\) depending on \(w,\lambda\)
such that \(b_n^\pm(y_n+g_n)\le(c+4\lambda-\sigma)n+O(1)\).
\end{theorem}
\begin{proof}
Take \(n\) even, reserve \(f=\lfloor\alpha n\rfloor\) sites
per pair as in Theorem~\ref{thm:signs}, and set
\(k=\lceil(c+4\lambda-\sigma)n/2\rceil,\ n'=n-2f,\ k'=k-f.\)
Here \(\alpha>0\) is sufficiently small, then \(\sigma>0\)
sufficiently small relative to \(\alpha\).
Use the graph construction on \(n'\) sites with \(k'\)
label bits per pair. When \(k'\le n'/2\), use all \(k'\)
random split levels without a last coupled block.
When \(k'>n'/2\) use the doubly fixed construction.
All \(2k\) bits label the full product. Use the random signs
on the reserved sites as before.

The expected loss in \eqref{eq:graphmiss} when \(k'\le n'/2\)
is at most \(2D_w^{n'/2}4^{-k'}\). The squared complete-pair
bound from unequal free positions is
\(O(n D_w^{n'/2}4^{-k'})\), including the reserved block.
These bounds have exponent at most
\(-4\lambda+\sigma+2(1-c)\alpha\), strictly below
\(-2\lambda\) for small \(\alpha,\sigma\).
The squared bound in the agreement case is
\(O(((1+1/D_w)/2)^{k'})\) or
\(O(D_w^{-n'/2}((D_w+1)/2)^{n'-k'})\), respectively.
At \(\alpha=\sigma=0\) its exponent is strictly below
\(-2\lambda\) by the same endpoint comparison as in
Section~\ref{sec:pathcount}. Both expressions agree at \(k'=n'/2\).
Continuity preserves the strict inequality.

The cross bound has exponent \(-2\lambda+\sigma/2\).
In \eqref{eq:triplesigned} the term with \(\vartheta^f\)
has exponent \(-2\lambda+\sigma/2+\alpha\log\vartheta\),
and the other has exponent \(-c/2-4\lambda+\sigma\).
Thus the cross and triple norms are \(o(g_n)\) in root mean
square, as are both complete-pair norms.

A single error has norm \(O(2^{(-\lambda+\sigma/4)n})\).
Its square is \(o(g_n)\). Its diagonal norm and scalar product
in absolute value with any array bounded by \(u^4 W\) are
\(o(g_n)\) as well. For the first use \(uH^{-1/2}\),
\(H=2^k\), and for the second use the no-exchange condition
on at least half the sites, which gains \(D_w^{-n/4}\)
by Cauchy--Schwarz. Expanding the square before adding singles
therefore gives \(F(A)^2+o(g_n)\) as an upper bound on the
expected squared worst error, using the same scale
\(1/(1+A^2)\). This fits \eqref{eq:margin}. Handle odd lengths
as before.
\end{proof}

\section{When the count approaches the singleton count}\label{sec:edge}

\subsection{A uniform bound from modulated Walsh coefficients}
For a Euclidean unit vector \(v\) indexed by words put
\[
 U(v)=\E_r\max_{\chi}\left|\sum_x v_x\overline{r(x)}\chi(x)\right|,
\]
where the maximum is over Walsh characters and \(r(x)\)
are independent uniform unit phases, or signs in the real model.
Parseval gives \(U(v)\ge1\).

\begin{lemma}\label{lem:walsh}
For every successful list, with the notation of
Theorem~\ref{thm:entropy},
\begin{equation}\label{eq:walshall}
 \eps\sqrt{1+A^2}\ge A+(1-u^2)B\max_j\sum_i m_i U(Q_{ij}).
\end{equation}
For every \(C>0,\delta>0\) there exists a constant \(M\)
independent of \(n\) such that \(U(v)\le C\) implies
\(t_M(v)\le\delta\).
\end{lemma}
\begin{proof}
Let \(H\) denote the maximum, attained say at \(x\).
Test against \(W r(x)\overline{r(z)}/T\).
In each term take a maximizing character \(\chi_i\) at \(x\).
Add \(u\) times the four functions
\(r\chi_i\lambda_x\), \(\chi_i\lambda_y\), \(\bar r\chi_i\lambda_z\), \(\chi_i\lambda_t\)
to the normalized tables. Take \(\lambda_x\) equal to the
phase of the maximizing sum and choose the unit scalars with
product one. Keep the first perturbation fixed and multiply
the other three by independent global signs. The coefficient
of their product contains the full replacement and the triple
leaving \(x\). Its expected projection is \(AS+BH\).
The constant term contains the nominal error and the single
replacement at \(x\). On the diagonal the latter reads a
modulated coefficient of the \(z\) table, so its expected
absolute diagonal mean is at most \(uH/L\).
Averaging the two squared norms and using Jensen gives
\(\eps^2\ge(1-S-uH/L)_+^2+(AS+BH)^2.\)
Use Cauchy--Schwarz as in \eqref{eq:parity}.

Suppose the second assertion fails. From counterexamples
delete increasingly many largest entries. Conditional Jensen
shows that deletion cannot increase \(U\). Normalizing the
tails gives unit vectors \(a\) with \(\|a\|_\infty\to0\)
and \(U(a)\le C/\sqrt\delta\). For fixed \(j\), sample \(j\)
independent uniform characters. The corresponding modulated
sums converge jointly to independent standard real or circular
normal variables. Indeed, given the characters, the variances
are one and the covariances \(\sum_x |a_x|^2\chi_k(x)\chi_l(x)\)
for \(k\ne l\) have mean square \(\sum_x|a_x|^4=o(1)\)
over characters. Conditional characteristic functions converge
in probability to their Gaussian limits by Taylor expansion
with remainder \(O_j(\sum_x|a_x|^3)\) for fixed coefficients.
Use real and imaginary parts of variance \(1/2\) in the
complex case. Averaging proves convergence. Applying it to
bounded truncations of the maximum contradicts the uniform
bound as \(j\to\infty\).
\end{proof}

\begin{corollary}\label{cor:bounded}
Suppose \(u=o(1)\) and \((\eps\sqrt{1+A^2}-A)/B\) is bounded
above. Then every successful list has \(K\ge c_*4^n\) for
some fixed \(c_*>0\). This applies for \(G<4\) and
\(0<g=O(2^{-\beta n})\), and for \(G\ge4\) at
\(u=a_0 2^{-(G-1)n/6}\).
\end{corollary}
\begin{proof}
By \eqref{eq:walshall} the mass \(S\) and each weighted sum
of \(U\)'s are bounded. Terms with any \(U\) above a large
constant have arbitrarily small total mass. For the rest
choose \(M\) by the lemma, taking the missed mass small enough
that the rectangles of Theorem~\ref{thm:entropy} leave at
most \((1-\eps)/2\) of the diagonal \(L^1\) mass uncovered.
Their number must be at least \((1-\eps)N^2/(8M^2)\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:advantage}]
For \(G<4\), combine \eqref{eq:law} with
Theorem~\ref{thm:signs} when \(\lambda=0\) and
Theorem~\ref{thm:interior} otherwise.
For \(G\ge4\) use Corollary~\ref{cor:bounded}. Keep singleton
pairs at distances within \(n^{2/3}\) of \(n/2\), losing \(o(1)\)
on the diagonal. In \eqref{eq:singletons} the cross term
is now at most \(4u^2 B_w^{n/4+o(n)}/N=o(1)\), since surviving
words determine the index, their squared supply weight sums
to \(B_w^j\) or \(B_w^{n-j}\), and \(\log B_w<1+G\).
The other terms sum to at most \(a_0^4+4a_0^3+o(1)\).
\end{proof}

For any nominal alphabet write \(e_n(u)\) for the infimum of
worst errors. If \(u=2^{-\tau n+o(n)}\), the threshold exponent
is \(\tau_c=\max(G/8,(G-1)/6)\). For \(0\le\tau<\tau_c\)
either \(A\) or \(B\) diverges, so \(e_n(u)\to1\) by
\eqref{eq:fourth}, the proof of Lemma~\ref{lem:walsh} with
\(H\ge S\), and the zero output. For \(\tau>\tau_c\)
the distance-restricted list above gives \(e_n(u)\to0\).
In particular
\[
 \lim_{p\to\infty}\lim_{n\to\infty} e_n(2^{-p})=1,\qquad
 \lim_{n\to\infty}\lim_{p\to\infty} e_n(2^{-p})=0 .
\]
For the second inner limit use \eqref{eq:singletons}.
If only nonzero mask entries could change,
the complete singleton list would have error at most
\((1+u/L)^4-1\), which tends to zero even for fixed \(u\).
Under \eqref{eq:absolute} zero tolerance is impossible at any
positive \(u\) by \eqref{eq:fourth}.

\subsection{The leading correction for complex tables}
\begin{proposition}\label{prop:veryedge}
For \(G<4\), at \(p=y_n+(4+o(1))d_n\) every successful
real or complex list has \(K\ge(1-o(1))N^2\).
The infimum of feasible precisions with complex nominal tables
also satisfies \eqref{eq:width}.
\end{proposition}
\begin{proof}
Take \(p=y_n+O(d_n)\) and a successful list.
Write \(m=\Re\mu(P)\) and \(M_i=\Re(\rho_i\eta_i)\), where
\(\rho_i=\sum_j Q_{ix}(j)Q_{iz}(j)\) and \(\eta_i\) is the
analogous sum for \(y,t\). Then \(m=\sum_i m_i M_i\).
In \eqref{eq:fourth} one can keep the entire nominal squared
error. Completing the square in \(m\), since
\(\eps^2=F(A)^2+O(B)\), gives
\(S-m=O(B),\ m\to1-\eps^2,\ \E_D|P-m|^2=O(B).\)
Terms with \(M_i<1-\sqrt B\) have mass \(o(1)\).

Use two independent fields \(r,s'\) of independent unit phases
(or fair signs). Define \(\omega=r(x)\bar r(z)s'(y)\bar s'(t)\).
As in Section~\ref{sec:dualmask} use a common character within
each term and oriented perturbations \(u e_j\), now taking
\(e_x=r\chi\bar\lambda,\ e_z=\overline{e_x}\), and similarly
for \(y,t\). On the discarded terms use independent uniform
orientations, so only the fourth-order term survives in expectation
after multiplication by \(\bar\omega\) off the diagonal.

On each retained term multiply \(Q_x,Q_y\) by inverse phases
so that \(\rho_i,\eta_i\) have the same argument tending to
zero. Suppress \(i\). Write at each word
\[
 Q_x(j)=a_j e^{\mathrm i(\theta_j+\phi_j/2)},\qquad
 Q_z(j)=b_j e^{\mathrm i(-\theta_j+\phi_j/2)}
\]
with nonnegative magnitudes and \(|\phi_j|\le\pi\).
At a zero product set the following weight to zero, and otherwise
put
\(h_j=\tfrac12(a_j+b_j)\cos(\phi_j/2)[|\phi_j|\le\pi/3].\)
Let \(H_1=\|h\|_2,\ v=h/H_1\).
We have \(1\ge H_1^2\ge2\Re\rho_i-1=1-o(1)\) since
\(h_j^2\ge a_j b_j(2\cos\phi_j-1)\).
Define \(H_2\) and a profile likewise on the other pair.

Choose one pair by a fair coin for weighting. For the first
pair use the field \(\zeta_j=r(j)e^{-\mathrm i\theta_j}\chi(j)\)
and \(Y=\sum_j v_j\zeta_j\).
Select the character with probabilities \(|Y|^2/N\) built
from the chosen pair. Conditional on this character, the
transformed fields are independent, with the chosen law weighted
by \(|Y|^2\) as before. On each pair let
\(\lambda=Y/|Y|\), using an independent uniform phase at zero.
For \(\nu=0,1\) let
\(k_j=\E_0 |Y|^{2\nu}\bar\zeta_j\lambda\)
under the ordinary phase law, using \(\nu=1\) on the chosen
pair. These numbers are real and nonnegative, vanish off the
profile, and satisfy
\(v\cdot k=\E_0|Y|^{2\nu+1},\ \sum_j k_j^2\le3.\)
By conjugation symmetry and differentiation of
\(\E_0 |Y|^{2\nu+1}\) in \(v_j\), the averaged subgradient
\((2\nu+1)k_j\) is real and nonnegative. Use zero at vanishing
modulus and convexity and evenness in that coordinate.
The norm estimate is Bessel's inequality and the fourth moment.

In the transformed product \(\prod_j(u+LQ_j\bar e_j)\),
the expected nominal factors in pair one have phases
\(\phi_j/2\) and magnitudes \(La_j k_j,Lb_j k_j\).
For distinct words \(j,l\) their joint moment is zero if
unselected, and otherwise
\(N a_j b_l e^{\mathrm i(\phi_j+\phi_l)/2} v_j v_l\)
in the circular case, twice this in the real case, by expanding
\(|Y|^2\). Thus off the diagonal at most three nominal factors
have a nonzero joint moment, each contributing an angle at most
\(\pi/6\) in absolute value. All such real parts are nonnegative.

On each pair write \(\beta_j=\E_0|Y|^j\), with a pair subscript
when needed, and \(E_i=\sum_{l=1}^2H_l(\beta_{1,l}+\beta_{3,l}-2)\).
Cauchy--Schwarz gives \(\beta_1\beta_3\ge1\), so \(E_i\ge0\).
The expected real projection on the unit direction
\(W\omega[x\ne z]/\sqrt{T^2-1}\) is at least
\[
  \sqrt{1-T^{-2}}
      \left(AS+B\left(4m-o(1)+\sum_{\rm retained}m_i E_i\right)\right).
\]
Here the expected triple factor on pair \(l\), in units of \(B\),
is \(H_l(\beta_{1,l}+\beta_{3,l})\) by the first moments.
The diagonal mean changes by \(O((u/L+u^2)S)=o(B)\)
using \(\|k\|_2\le\sqrt3\) for a single error.
Projecting also on the diagonal and completing the square gives
\[
 \eps^2\ge F(A+4B)^2+c_1 B\sum_{\rm retained}m_i E_i-o(B)
\]
for some \(c_1>0\). Comparing at \((4\pm\eta)d_n\) as in
Theorem~\ref{thm:law} proves the threshold claim.

At \((4+o(1))d_n\) the weighted excess tends to zero.
Whenever \(\beta_1+\beta_3\to2\) we have
\(|Y|\to1\) in \(L^2\). The sixth moment is at most \(15\)
by expanding and pairing the indices. Thus \(\E_0|Y|^4\to1\).
This moment is \(2-\sum v_j^4\) in the circular case and
\(3-2\sum v_j^4\) over the reals, forcing \(\max v_j^2\to1\).
Since \(H_l\to1\), both original tables of that pair have
squared mass \(1-o(1)\) at the same word. By Markov's inequality
this applies outside a set of terms of mass \(o(1)\).
Each remaining term therefore has all but \(o(1)\) of its
normalized diagonal mass at one pair of words.
Since \(\E_D|P-m|^2\to0\) with \(m\) bounded below, the union
of these pairs covers \(1-o(1)\) of the diagonal.
\end{proof}

\subsection{The boundary and the squared channel}
\begin{theorem}\label{thm:sat}
Let \(G<4\) and \(g_n=2^{-\beta n+o(n)}>0\).
At \(p=y_n+g_n\) every successful list with complex perturbations
needs \(2n-o(n)\) selector bits. The same holds over the reals
if \(h_{\rm col}=-\log(p_w^2+(1-p_w)^2)\le G/4\).
The sufficient condition for real signs starts at a weight
in \((2.141123,2.141124)\), by monotonicity and taking fourth powers.
\end{theorem}
\begin{proof}
Write \(p'=p_w,\ h=h_2(p'),\ I=1-h\).
For all weights here \(I>\beta\), since it holds at \(D_w=3\)
and \(I\) increases while \(\beta\) decreases.

Use \(K=K_{p'}^{\otimes n}\) and the field \(r\) of
Lemma~\ref{lem:walsh}. For unit \(v\) set
\(Z_y=(L/u)\sum_x v_x\overline{r(x)}K(y\mid x)\) and
\(\Delta(v)=N^{-1}\sum_y(\E|1+Z_y|-1)\).
Use \(Wr(x)/T\) as test and perturb the normalized \(x\)
table by \(ur(x)\). At the other three terminals use the
three-sign test of Theorem~\ref{thm:entropy}. The phase at the
observing terminal \(t\) is now chosen to take the modulus
of \(1+Z_y\) at its observed word \(y\).
The projection of the product-sign coefficient, averaged over
the field, is \(A(S+\sum_i m_i\Delta(Q_{ix}))\).
The single \(x\) replacement in the constant coefficient
averages to zero. As before,
\begin{equation}\label{eq:complexloss}
  A\sum_i m_i\Delta(Q_{ix})\le\eps\sqrt{1+A^2}-A=O(g_n).
\end{equation}

Fix \(0<\delta<1\) and \(\eta>0\). Suppose along a subsequence
that \(v\) has squared mass \(m\ge\eta\) outside its largest
\(\lfloor2^{\delta n}\rfloor\) coordinates and
\(\Delta(v)=O(g_n)\). Drop these largest coordinates by
conditional Jensen. Continue to write \(Z_y\) for the tail sum.
The normalized tail law \(\pi\) has entropy at least
\(\delta n/2\) by its largest atom. Set
\begin{align*}
 V_y&=\sum_x\pi(x)K(y\mid x)^2,\qquad
 t_y^2=\E|Z_y|^2=mNu^{-2} V_y,\\
 \theta&=(p')^2 2^{h_{\rm col}},\qquad E=\{y:t_y\ge4\}.
\end{align*}
On \(E\) the gain \(\E|1+Z_y|-1\gtrsim t_y\) by Khintchine.
For complex phases it is also \(\gtrsim t_y^2\) outside \(E\).
Indeed the angular average at radius \(s\) exceeds one by at
least \(s^2/(4(1+s))\), by rationalizing
\(|1+s e^{i\varphi}|-1-s\cos\varphi\). Use
\(\E|Z_y|^4\le2t_y^4\) and Cauchy--Schwarz to get a fixed
probability of radius at least \(t_y/2\).

Let \(K_j\) use crossover \(\theta\) in the first \(j\) sites
and \(p'\) elsewhere, and write \(Q_j=\pi K_j\).
Then \(V_y=2^{-nh_{\rm col}}Q_n(y)\).
For any fixed \(\xi>0\), uniformly in \(j\), there is a
submeasure \(Q'_j\le Q_j\) missing exponentially little mass with
\[
                Q'_j(y)\le2^{(h+\xi)n} V_y .
\]
Indeed under \(K_j\), the log likelihood ratio of its row to
the squared row of \(K\) sums independent bounded variables
with means \(h_{\rm col}\le h\) or \(h\). Discard the upper tail.
Consequently if \(\sum_{y\in C}t_y^2=O(Ng_n)\), then
\(Q_j(C)\) is exponentially small, since
\(2^{(h+\xi)n}u^2g_n=2^{-(I-\beta-\xi)n+o(n)}\).
Choose \(\xi<I-\beta\). For complex phases this gives
\(Q_0(E)=1-o(1)\).

For real signs we first prove \(Q_n(E)=1-o(1)\).
This is immediate if \(h_{\rm col}<G/4\), since then
\(t_y^2/(NQ_n(y))\) grows exponentially.
At equality this ratio is bounded above and below.
If \(Q_n(E^c)\) stays positive along a subsequence, so does
the mass where \(t_y<4\) and \(NQ_n(y)\) lies between fixed
positive constants. There the largest posterior atom
\(\pi(x)K_n(y\mid x)/Q_n(y)\) tends to zero in probability.
Indeed for any atom above a fixed threshold, \(\pi(x)K_n(y\mid x)\)
lies between fixed multiples of \(1/N\). For given \(x\) this
requires one of a bounded number of noise weights, of total
probability \(O(n^{-1/2})\) under \(K_n\). Average in \(x\)
and divide by the threshold. On a subset of positive uniform
mass the maximal atom thus tends uniformly to zero. The sign
sum \(Z_y/t_y\) has these atoms as squared coefficients, hence
converges to a standard normal along every such sequence of
words. Its gain stays bounded below by a positive constant,
by symmetry and the lower bound on \(t_y\). This contradicts
\(\Delta(v)=o(1)\).

Couple all \(Q_j\) by changing one noise bit at a time, keeping
the input fixed. Across one change \(t_y\) increases by at most
a factor \((1-p')/p'\). To enter \(E\) one must visit
\(4\le t_y\le4(1-p')/p'\), where the sum of \(t_y^2\) is
\(O(Ng_n)\) by the gain bound. The union bound over \(j\)
now gives \(Q_0(E)=1-o(1)\) also for real signs.

Finally \(\mathsf H(Q_0)\ge(h+\zeta)n\) for some \(\zeta>0\).
Condition on past input bits in the entropy chain rule.
A positive fraction of conditional input entropies exceed
\(\delta/4\), increasing the corresponding output entropies
above \(h\) by a fixed amount. Hence \(Q_0(y)\le2^{-(h+\zeta/2)n}\)
on a set of positive mass, by splitting entropy at this level.
Intersect with \(E\) and take \(\xi<\zeta/2\). Summing there gives
\[
 \Delta(v)\gtrsim B\sum_y\sqrt{V_y}
      \gtrsim B\,2^{(\zeta/4-\xi/2)n}\sum_y Q'_0(y),
\]
with both sums restricted to the intersection, contradicting
\(\Delta(v)=O(g_n)\). Thus by \eqref{eq:complexloss} the total
mass of terms with such tails tends to zero at every terminal.
Since \(S=O(1)\), take \(\eta\) sufficiently small in the
rectangle argument of Theorem~\ref{thm:entropy}. This gives
\(\log K_{\rm list}\ge(2-2\delta)n-O(1)\).
Let \(\delta\downarrow0\).
\end{proof}

\section{Integer precision at weight two}\label{sec:integer}

Set \(w=2,\ \gamma_0=(\log3)/8,\ z=\log(\eps^{-2}-1)/8\),
\(p_0(n)=\lfloor n\gamma_0+z\rfloor+1\) and
\(g_n=p_0(n)-y_n\in(0,1]\).
For masks let \(p_n\) be the least feasible integer precision
and \(\Delta_n=b_n^{\mask}(p_n)-b_n^{\mask}(p_n+1)\).

\begin{theorem}\label{thm:integer}
For each fixed \(0<\eps<1\), eventually
\(p_n\in\{p_0(n),p_0(n)+1\}\), and
\begin{equation}\label{eq:integergap}
 \Delta_n=4\log(1/(p_n-y_n))+O_\eps(1).
\end{equation}
\begin{enumerate}
\item For every such tolerance,
\(\Delta_n=4\log n+O_\eps(1)\) along an infinite subsequence.
For almost every tolerance,
\(\limsup_n\Delta_n/\log n=4\).
For each algebraic tolerance \(\Delta_n=O_\eps(\log n)\).
\item At the minimum integer precision, the lower limit of
\(b_n^{\mask}(p_n)/n\) is \(c\).
The limit exists and equals \(c\) outside a set of Hausdorff
dimension zero. In every open tolerance interval each
\(s\in[c,2]\) occurs as the upper limit for uncountably many
fixed tolerances.
\item At \(s=2\) the tolerances can be chosen so that
\(p_n=p_0(n)\) and the mask and unrestricted complex costs
are both exactly \(2n\) at infinitely many lengths.
\end{enumerate}
\end{theorem}
\begin{proof}
Rounding and \eqref{eq:integergap} follow from
Theorem~\ref{thm:law}, as the extra bit gives cost
\(cn+O_\eps(1)\). Since \(\gamma_0\) is irrational,
\(1/2\le g_n\le3/4\) infinitely often, giving the lower limit.
For arbitrarily large \(q\) there is a
reduced fraction \(a/q\) with
\(|\gamma_0-a/q|<q^{-2}\). For \(q\le n<2q\) approximate
\(z+n\gamma_0\) by \(z+q\gamma_0+(n-q)a/q\).
The approximations form a uniform grid modulo one and have
errors less than \(1/q\). A grid point between \(2/q\) and
\(4/q\) below an integer gives \(1/q<g_n<5/q\). Hence
\(p_n=p_0(n)\) there and \eqref{eq:integergap} gives the
claimed subsequence.

On any compact interval of \(z\), the condition \(g_n<t\)
covers a bounded number of intervals of length at most \(t\).
Taking \(t=n^{-1-\eta}\) for positive rational \(\eta\)
and summing proves the almost-everywhere upper bound.
Taking \(t=2^{-\eta n}\) instead gives a convergent sum of
every positive power of the lengths. Off a set of Hausdorff
dimension zero, \(\log(1/g_n)=o(n)\). The change of variables
is locally bi-Lipschitz. For algebraic \(\eps\), apply the
Baker--W\"ustholz bound \cite{BW} to the nonzero linear form
\(8(\ln2)g_n=8p_0(n)\ln2-n\ln3-\ln(\eps^{-2}-1).\)
Omit any zero logarithm. The arguments are positive algebraic
numbers, the integer coefficients \(O_\eps(n)\). Hence
\(g_n\ge n^{-C_\eps}\) eventually.

Fix \(s=c+4\lambda,\ 0<\lambda\le\beta\), and a compact
\(z\)-interval of positive length.
At selected lengths \(n\) use closed subintervals defined by
\begin{align*}
 2^{-\lambda n}\le g_n\le2\cdot2^{-\lambda n}
                           &\quad(\lambda<\beta),\\
 (4+1/n)d_n\le g_n\le(4+2/n)d_n
                           &\quad(\lambda=\beta).
\end{align*}
Each lies just to the left of an integer translate of
\(-n\gamma_0\), and has length at least \(2^{-C_0 n}\)
for some fixed \(C_0\) at large lengths. For the second case
use \(d_n=2^{z-\beta n}/(4\ln2)\) and differentiate the endpoints
as functions of \(z\). These intervals allow precision \(p_0(n)\).
At the endpoint scale this follows from the remainder in
Corollary~\ref{cor:exactbin}, which is \(o(B/n)\) uniformly
on compact intervals.

The same logarithmic form bound for \(2,3\) gives
\(\|k\gamma_0\|_{\mathbb R/\mathbb Z}\ge c_0 k^{-d}\)
for all \(k\ge1\), with \(c_0,d>0\).
Inside a parent of length \(\delta\) at \(n\), we can place
two disjoint children at indices \(2n\le n'\le2^{C_1 n}\)
for a fixed \(C_1\). Indeed, pigeonholing gives a step
\(k=O(1/\delta)\) with distance from an integer between
\(c'\delta^d\) and \(\delta/16\). Starting at \(2n\),
\(O(\delta^{-d})\) such steps suffice to place centers well
inside two separated quarters, where the children fit by
exponential decay.

Along any nested path, for \(n<j<n'\) and \(j\le C_2n\)
we have
\(g_j\ge c_0(C_2n)^{-d}-g_n\).
For \(j>C_2n\) compare to the next selected length instead,
getting \(g_j\ge c_0(n')^{-d}-g_{n'}\).
Taking \(C_2>C_1 d/\lambda\) shows that
\(g_j/2^{-\lambda j}\to\infty\) uniformly between the
selected lengths. Thus all sufficiently late lengths on the
path have \(p_n=p_0(n)\), and \eqref{eq:law} gives upper limit
\(c+4\lambda\). Distinct paths give distinct fixed tolerances.
For \(\lambda=\beta\), Proposition~\ref{prop:veryedge}
forces more than \(N^2/2\) products at the selected lengths
even over the complex numbers. The singleton optimum proves
the matching \(2n\)-bit upper bound.
\end{proof}

\section{A finite certificate at weight two}\label{sec:finite}

\begin{proposition}\label{prop:4096}
At \(n=4096,w=2,\eps=1/100\), the minimum integer precision
is \(814\) for masks and for unrestricted real or complex
tables. The minimum selector cost at \(814\) for nonnegative
tables and for masks lies between \(3251\) and \(3261\) bits.
Unrestricted real and complex tables need at least \(2283\) bits.
\end{proposition}
\begin{proof}
At \(p=813\) the squared lower bound \eqref{eq:fourth} is
\(3^{4096}/(2^{6504}+3^{4096})>10^{-4}\).
At \(p=814\), \eqref{eq:pairconverse} rules out
\(\log K\le2282\). Indeed \(L_0<2^{-13}\), and the entropy
argument of \(M_w\) is then at least \(h_2(0.19975)\).
The coupling with both off-diagonal cells \(0.1857\)
gives \(841+13+4096M_w(h_2(0.19975))>2282\).
For nonnegative tables apply \eqref{eq:shares} and
the constant-sign test \(4Tu^3H\le\eps\) of
Theorem~\ref{thm:profile} (valid at every weight), giving
\[
 K\ge\frac{256(1-\eps)^6}{(1+\eps)^2\eps^4}\,u^{12}3^{2n}
                   >2^{3250}\qquad (u=2^{-814}).
\]

Fix \(u=2^{-814}, h=2048,k=1630,r=418\).
Use Section~\ref{sec:field} with \(k,k+1\) label bits and
\(r,r-1\) free positions on \(I,J\) respectively. Take
\(m=26\) random split levels and \(l=k-m=1604\) coupled
positions per half. Append on \(J\) one more bit plus an
independent uniform linear form on its free bits. Both field
embeddings retain the degree bound. All coefficients are one.

In addition to the graph tests, require each opposite word
to have distance in \([448,1600]\) from \emph{every} graph word
on the corresponding half. Write
\(P_b(j)=\Pr\{{\rm Bin}(2048,b)\le j\}\). The expected squared
nominal loss is at most
\begin{equation}\label{eq:finiteloss}
    D_0=\frac{5T}{4\cdot4^k}
                +2(2^r+2^{r-1})P_{1/2}(447).
\end{equation}
The two contributions are \eqref{eq:graphmiss} applied separately
and a union bound. For a single error the remaining fixed
graph word witnesses both distances in the band. Exchanges all
change the distance in the same direction, so at most \(1152\)
are allowed on the permitted half. The sum of the four single
norm bounds has square bounded, with \(v=707107/10^6>1/\sqrt2\), by
\(4(1+v)^2u^2 T\,2^{-k} P_{2/3}(1152)<2^{-80}.\)

Put \(s_0=Tu^2/2^k,\ t_0=Tu^3/2^{k/2}\), and
\(P_0=A+4v s_0+2(1+v)t_0\).
The sum of the cross, triple and full envelopes including
the radius factors is bounded pointwise by \(P_0 W/T\),
by the same counts as in \eqref{eq:treecosts}.
For the complete pairs let \(Z_{xz},Z_{yt}\) count compatible
leaves before deletion at the indicated survivors. Define
\(R_1=s_0 Z_{xz}/2,\ R_2=s_0 Z_{yt}.\)
The pair envelopes are \((W/T)R_i\).
Over the tree and the law \(\mathbb P\), the estimates of
Section~\ref{sec:pathcount} give
\begin{align*}
 \E(R_1+R_2)&\le 3s_0/2+2u^2,\\
 \E(R_1+R_2)^2&\le3(m+1)s_0^2+16A(2/3)^m .
\end{align*}
For unequal free parts the extra label doubles \(Z_{xz}\),
which cancels its factor \(1/2\). For \(Z_{yt}\) the extra
check succeeds with probability \(1/2\) independently of
the preceding levels. These give the first terms in both
bounds, using \((a+b)^2\le2a^2+2b^2\). For equal free parts,
all nonsplit positions in the constrained half must agree,
including the additional position when present. The mean
of each scaled count from this event is at most
\(s_0\,3^{-(h-m)}2^l(2/3)^m=u^2\).
Its second moment is at most \(4A(2/3)^m\), by
\(M_m\le4(8/9)^m\).

The nominal error is diagonal, where the envelope equals
\(P_0/T+2u^2\). Thus before singles the expected squared
worst error is at most
\begin{align*}
 D_0+P_0^2+2P_0(3s_0/2+2u^2)
       &+3(m+1)s_0^2\\
       {}+16A(2/3)^m&+2(P_0/T+2u^2)\\
                      &<96\cdot 10^{-6}.
\end{align*}
Finally \(\sqrt{96\cdot10^{-6}}+2^{-40}<1/100\).
A deterministic list therefore exists with \(2k+1=3261\)
selector bits.
\end{proof}

\begin{corollary}[A finite advantage of signs]\label{cor:finitesign}
For \(w=\sqrt{14}, n=4096,\eps=1/100\) in either model,
the selector costs satisfy
\[
\begin{array}{@{}rcc@{}}
 \toprule
 p & \text{Nonnegative tables and masks} & \{0,\pm1\}\\
 \midrule
 1538&6158&\le5970\\
 1602&5387&\le5128\\
 \bottomrule
\end{array}
\]
Thus signs save at least \(188\) and \(259\) bits, respectively.
\end{corollary}
\begin{proof}
Use the same odd-error lower bound as in
Proposition~\ref{prop:4096}, replacing \(3^{2n}\) by \(T^4\).
This gives \(5387\) bits at \(p=1602\).
At \(p=1538\) use \eqref{eq:gated} with \(M=2^{1280},l=655\).
By binomial summation \(e_0<2^{-220},e_1<2^{-33}\),
and \(e_2<2^{-128}\). With \(\eta=2^{-30}\), the restricted
shares in \eqref{eq:shares} give
\[
 \frac{\eps}{1-\eta}\ge A(1-\eps)+
       \frac{4Tu^3(1-\eps-\eta)^{3/2}}{\sqrt{1+\eps}\,K^{1/4}}.
\]
Raising to power four after subtracting the first term
gives \(K>2^{6157}\).
For achievability fix \(k,l\) label bits per respective
opposite pair as in Theorem~\ref{thm:signs} for \(G>2\).
On the \(d=k+l-n\) doubly fixed sites keep distances
\(\lceil .42d\rceil\) through \(\lfloor .58d\rfloor\).
Write \(P_a\) for this band probability under \({\rm Bin}(d,a)\)
and \(f=n-\min(k,l)\). With unit coefficients the error
before triples is at most
\begin{align*}
 \sqrt{1-P_{1/2}} &+4u2^{-(n-f)/2}8^{f/2}+2u^2 8^{f/2}\\
     &+4u^2T2^{-(k+l)/2}\sqrt{P_{1/16}}+A .
\end{align*}
For masks add \(2Tu^3(2^{-k/2}+2^{-l/2})\).
For signed rows \(k=l\), add
\(4Tu^3 2^{-k/2}\sqrt{2^{-k}+4(.94195)^f}\)
by \eqref{eq:triplesigned} and \(\vartheta<.94195\).
The resulting rational upper comparisons are
\[
 \begin{array}{@{}rrrcr@{}}
 \toprule
 p&k&l&\text{Signs}&\text{Error below}\\
 \midrule
 1538&3079&3079&\text{no}&.00944\\
 1538&2985&2985&\text{yes}&.00973\\
 1602&2693&2694&\text{no}&.00954\\
 1602&2564&2564&\text{yes}&.00799\\
 \bottomrule
 \end{array}
\]
Each square root can be rounded up to a multiple of \(2^{-80}\)
after squaring its entire summand. The signed bounds hold in
root mean square over independent sign functions.
\end{proof}

\section{Conclusion}
The channel converse separates exact from critical precision
at \(w=\sqrt{14}\) even for complex tables. The unrestricted
comparison at weight two and fixed positive margin remains open,
as does the signed rate below \(G=4\). Does the projection
formula extend to complex nominal tables? Can one remove
the collision entropy condition for real signs in
Theorem~\ref{thm:sat}?

\emph{Reproducibility.} With Python 3.9 or later, run
\texttt{python3 -I -B anc/verify.py} to check short examples
and length-\(4096\) inequalities without building exponential lists.

\section*{Acknowledgment}
OpenAI Codex generated and revised text in all ten sections,
helped derive the channel, projection, coding, sign and integer
arguments, checked related literature, and wrote the figure
and verification code. The author assumes responsibility for
all claims and proofs in this paper.

\end{document}